\documentclass[11pt,a4paper]{article}
\usepackage[width=160mm,top=25mm,bottom=28mm,footskip=13mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{enumitem}
\usepackage[unicode,bookmarksnumbered,hidelinks]{hyperref}
\hypersetup{pdftitle={Uniform Decidability of All Integer Levels of the Dot-Depth and Straubing--Th\'erien Hierarchies},pdfauthor={Qian Peng and Peiwei Wu},pdfsubject={Regular languages and finite monoids}}
\newtheorem*{mainthm}{Main theorem}
\newtheorem*{treethm}{Finite model theorem}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\BPol}{\operatorname{BPol}}
\newcommand{\Pol}{\operatorname{Pol}}
\newcommand{\Bool}{\operatorname{Bool}}
\newcommand{\ST}{\mathrm{ST}}
\newcommand{\DD}{\mathrm{DD}}
\setlist{leftmargin=1.8em,itemsep=.24em,topsep=.38em,parsep=.14em}
\setlist[itemize]{label=\(\bullet\)}
\title{Uniform Decidability of All Integer Levels of the Dot-Depth and Straubing--Th\'erien Hierarchies}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{\texttt{qianpeng@student.unimelb.edu.au}}} \and Peiwei Wu}
\date{December 29, 2026}

\makeatletter
\let\fulltitle\@title
\def\@title{\parbox{.79\textwidth}{\centering\fulltitle}}
\makeatother

\begin{document}
\maketitle
\begin{abstract}
We decide finite-list covering at every integer level \(n\ge0\) of
the dot-depth and Straubing--Th\'erien hierarchies, with the level,
alphabet and automata as input. This gives separation and membership
at the same level. The algorithm also works over any finite
quotient-closed Boolean basis supplied as input. Independently and
contemporaneously, Wu and Zhao obtained dot-depth covering via
simultaneous agreement of automaton states.

The known passage from covering at one level to membership at the
next leaves open how to recover covering after Boolean closure.
We characterize failure of covering by agreement on Boolean tests
and certify this agreement by trees of positive comparisons. At a
fixed word and index, with higher grades bounded, strict descent of
principal two-sided ideals in a finite ordered quotient bounds the
number of successive correction stages independently of all template
widths. For a fixed finite labeling morphism and \(n\ge1\),
we also compute one finite family of tests per index that suffices
simultaneously for all finite rooted trees of outward comparisons and
agreements up to \(n\) with a free root. We obtain no elementary time bound.
\end{abstract}

\section*{Introduction}
\pdfbookmark[1]{Introduction}{intro}

Given a finite automaton and an integer \(n\ge0\), does the language
of the automaton belong to level \(n\) of the dot-depth hierarchy?
We can check any proposed description at that level by comparing two
automata. The difficulty is to tell when no such description exists.
We shall solve the more general problem of covering. Can finitely
many languages at the proposed level cover a given language \(K\)
if each of them must miss at least one language from a given list?

Consider \(K=\{a,ab\}\) over \(\{a,b\}\), with forbidden languages
\(\{a\}\) and \(\{ab\}\). Suppose first that we may use only positive
combinations of tests for the occurrence of a scattered subword.
Every such test that holds on \(a\) also holds on \(ab\). Any member
covering \(a\) would therefore meet both forbidden languages, so no
positive cover exists. Once Boolean combinations are allowed, the
test ``contains \(b\)'' and its complement give a cover. We have just
compared the first positive level of the Straubing--Th\'erien
hierarchy with its Boolean closure.

For a finite alphabet \(A\), set
\[
 \ST=\{\varnothing,A^*\},\qquad
 \DD=\{\varnothing,\{\varepsilon\},A^+,A^*\}.
\]
Polynomial closure \(\Pol\) takes finite unions of products with letters
marked between successive factors. Write \(\BPol=\Bool\circ\Pol\) for
its Boolean closure. We use \(B_n=\BPol^n(B_0)\), starting at \(\DD\)
for dot-depth and at \(\ST\) for Straubing--Th\'erien.

\begin{mainthm}
There is a single algorithm which, given \(A\), \(B_0\in\{\DD,\ST\}\),
an integer \(n\ge0\) and finite automata over \(A\) for
\(K,L_1,\ldots,L_d\), decides whether there exists a finite
\(\mathcal C\subseteq B_n\) such that
\[
 K\subseteq\bigcup_{C\in\mathcal C}C
 \qquad\text{and}\qquad
 \forall C\in\mathcal C\ \exists i\in\{1,\ldots,d\}\quad C\cap L_i=\varnothing .
\]
In particular, separation and membership in \(B_n\) are decidable uniformly in the same parameters.
\end{mainthm}

For \(d=1\) the union of a cover separates \(K\) from \(L_1\), and a
single separator suffices. If \(d=1\) and \(L_1=A^*\setminus K\), the
union must equal \(K\). Since \(B_n\) is closed under finite unions,
a cover then exists precisely when \(K\in B_n\). With an empty
avoidance list the question reduces to emptiness of \(K\). We also consider
the finite/cofinite convention for dot-depth.

\subsection*{From one level to all levels}
Cohen and Brzozowski introduced the dot-depth hierarchy in
1971~\cite{CB}. The monoid formulation and its relation to dot-depth
are developed in the work of Th\'erien~\cite{Therien} and
Straubing~\cite{Straubing}. Knast~\cite{Knast} characterized dot-depth
one. Pin~\cite[Problems 1 and 2]{Pin} surveys the questions of level
decidability and separation. We use covering in the sense
of Place and Zeitoun~\cite{PZ19,PZ2}.

The obstacle to induction is the Boolean step. For a prevariety
\(\mathcal D\), that is, a Boolean algebra of regular languages closed
under left and right quotients by words, put \(\mathcal C=\BPol(\mathcal D)\).
Place and Zeitoun proved the implication
\[
 \text{decidable }\mathcal C\text{-covering}
 \quad\Longrightarrow\quad
 \text{decidable }\BPol(\mathcal C)\text{-membership}
\]
\cite[Corollary 58 of the full paper]{PZ24}. Their level-two covering
algorithms~\cite[Corollaries 3.11 and 3.12]{PZ2} therefore give level-three
membership for both hierarchies~\cite[Corollary 60]{PZ24}. See also
\cite[Corollary 12.3, Theorem 12.6 and Corollary 12.7]{PZ26}.
To iterate the implication one would need \(\BPol(\mathcal C)\)-covering.
Our earlier algorithm~\cite{PW} treated covering at level three,
giving membership at level four. Here we decide covering itself at
an arbitrary input level.

\subsection*{Why a tree of comparisons is needed}
Why does it matter that several comparisons hold at once? Even for
a chain of three elements, checking the two comparisons separately
can lose the middle witness. Consider an order with just
two strict comparisons, \(x<y\) and \(u<v\), and give \(x,v\) the
label \(a\) and \(y,u\) the label \(b\). Both \(ab\) and \(ba\) occur
on chains, but \(aba\) cannot occur. Indeed, the first comparison
requires \(y\) in the middle and the second requires \(u\). There is a
similar difficulty with branching. If \(x,u\) carry \(a\) and \(y,v\)
carry \(b,c\), no single \(a\) supports both successors. These examples
concern the order alone.

To see how this difficulty arises in covering, write \(x\le_i y\)
if every positive test at index \(i\) that holds on \(x\) holds on
\(y\). In the profinite word space \(W\), failure of covering at level
\(i\) amounts to finding one word in the clopen extension of each
given language so that all these words agree on the Boolean tests at
that level. We
call the values of a finite recognizing morphism \(\mu\) labels.
A set of labels has representatives in a common Boolean class precisely
when every finite string of those labels can be read on a
\(\le_i\)-increasing chain, allowing equalities.

We therefore ask for a realization of a whole tree of comparisons
with one word at each vertex. Such a demand, annotated with integer
grades recording stages of insertion, is called a \emph{request}.
To account for arbitrarily long chains with a finite list of rules,
we allow a rule to refer back to its own conclusion through a request
of strictly smaller well-founded measure. Why does counting vertices
not suffice? The insertion rule relies on the implication
\[
 v\le_{i-1}w \quad\Longrightarrow\quad
 w^{\omega+1}\le_i w^\omega v w^\omega .
\]
At \(i>1\) the middle word \(v\) must have \(w\) as a child, since all
the demands on the two flanks have to hold at this same \(w\). Thus
one vertex can give rise to two. A multiset of weights along a path
accounts for this replacement. The measure also records the largest
grades at higher indices, even when they occur off the path.

It remains to find one finite list that suffices. In the completeness
proof a permission to attach branches is a downset of finite trees
called templates. Their vertices carry colors recording labels, grades
and higher requirements. A permitted branch has a witnessing template
in the downset. Several vertices of the branch may map to the same
template vertex. When a product is split, repeated lifting of cuts
gives a common comparison class on each side at that vertex, although the limiting
representatives of these classes may depend on the color.

The width at each index bounds the number of vertices of a template.
Increasing a width changes the finite monoids in which we record the
requirements. A bound on the grades in terms of the sizes of these
monoids could therefore cease to apply as soon as we choose a width
large enough for the next insertion. We break this dependence by
fixing a word \(u\), an index \(j\) and bounds \(\beta\) on the higher
grades. The profile of \(u\) records all templates that can be
satisfied above \(u\). A finite ordered quotient \(Q\), depending
on \(u,j,\beta\), recognizes containment of this entire profile at
all widths. Each necessary correction entails a strict drop of principal two-sided
ideals in \(Q\). This bounds the number of successive correction stages
independently of the widths. Compactness then lets us transfer whole
branches to finitely many representatives while retaining the higher
grades already fixed. We can consequently choose each width and then
its grade cap before turning to the next lower index.

Only the existence proof requires these choices. The algorithm searches
in parallel for a finite list certifying agreement and a finite family
of tests ruling it out. This yields a computable witness bound, with
no elementary or primitive-recursive estimate.

\subsection*{Extensions and related proofs}
For a finite quotient-closed Boolean basis, level-one covering is due
to Place and Zeitoun~\cite[Theorem~3.7]{PZ2}. By changing the bottom
tests we obtain all integer levels with the basis itself as input.
There is a further uniformity with respect to the tree. Before seeing
any tree, we can compute finite tests that decide every finite rooted
tree of outward comparisons and agreements at possibly different
indices up to \(n\). The vertices have prescribed finite labels, with
no prescribed root class. On paths this gives an automaton for the
entire language of \(\Sigma_n(<)\)-chains of a morphism in the
Straubing--Th\'erien case~\cite[Section~5.1]{PZChains}. The archived
Lean~4 proofs cover the main theorem for complete DFAs over the two
classical bases and the fourteen numbered statements. The two
extensions just described are proved here in the text.

Independently and contemporaneously, Wu and Zhao~\cite[Theorem~2.2]{WZ}
decide simultaneous agreement for an arbitrary finite list of DFA
states, uniformly in the integer dot-depth level over finite nonempty
alphabets. They explicitly derive finite-list covering by taking tuples
of final states in a product automaton. They also obtain separation
and membership, and deduce half-level membership by
\cite[Theorem~50]{PZ19}. Their formalization includes a single program
for membership on encoded inputs, with the level as an argument.

At positive integer levels the two classical covering problems are
interreducible. For separation see also~\cite[Theorem~65]{PZ19}.
The successor transfer~\cite[Theorem~4.12 and Proposition~6.2]{PZSucc}
reduces dot-depth covering to Straubing--Th\'erien covering. It applies
to the nontrivial lattice \(\mathrm{B}\Sigma_n(<)\), closed under
right quotients and inverse morphisms, with the joint input recognizer.
We give the reverse reduction by padding. Thus
the classical covering conclusions also follow from~\cite{WZ} by
reduction, with the empty alphabet and level zero handled directly.
Wu and Zhao also use strict growth in the number of two-sided divisors,
well-quasi-ordering of trees, compact ordered spaces and stabilization
on finite families of shapes~\cite[Sections~3 and~8--10]{WZ}.
Our construction uses the ordered quotient for a prescribed profile
and treats the basis through the atom and bottom insertion rules.

For half levels the manuscript in Li's repository~\cite{Li} decides
separation, covering and simultaneous realization of a given finite tree
of positive comparisons over finite bases. The accompanying
note~\cite{LiNote} isolates a remaining Boolean test involving two
incomparable idempotents. We adapt the two-precision
construction~\cite[Proposition 4.1]{Li} and repeated lifting of a
cut~\cite[Proposition 6.1]{Li}. The original stage bound is
\(|B\times D|\) for fixed finite monoids, and our level-three
proof~\cite{PW} used \(|M\times D_2|\) in its notation.
We give the arguments here, including the finite-height form of
Simon's factorization forest theorem~\cite{Simon}.
The January 2025 argument of Barloy et al.~\cite{BCPS} was withdrawn
following a gap in the proof of Lemma~19. No decision theorem from
these preprints is needed.

Two companion papers use related constructions. With a neutral-element
test for a group basis, one can adjoin the fibers of a supplied finite
monoid morphism~\cite[Section~9.4]{PWgroup}. The trivial group case
recovers the positive integer levels over finite bases.
Our work on infinite words~\cite[Sections~4 and~11.3]{PWinfinite}
uses one list for arbitrary normalized trees of positive comparisons
over the Straubing--Th\'erien basis, also with a two-slot variant.
Here we give the one-list argument over any finite basis and use
it to compute an exact finite model, including agreement edges.
Neither companion is needed for the proofs below.

Sections~\ref{sec:1}--\ref{sec:3} reduce covering to agreement and
prove the soundness of the rules. Sections~\ref{sec:4}--\ref{sec:6}
develop the enlargement argument and apply it to template monoids.
Sections~\ref{sec:7}--\ref{sec:9} establish the width-independent
bound, transfer and completeness, then prove the two extensions.
The last section treats the algorithm and its bounds.
Appendices~\ref{sec:A}--\ref{sec:D} give alternative constructions
of the quotient and width bound, an obstruction at a prescribed
class and aperiodic examples using every insertion index.

\subsection*{Notation}
The comparison \(x\le_i y\) concerns words in a realization. The relation
\(R'\preceq_j R\) concerns the grade annotations of two requests on
the same tree. It allows changes that preserve the descent used in the
soundness proof.

\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Symbol & Meaning\\
\midrule
\(A,M,\mu,W\) & Alphabet, image monoid, morphism and profinite word space\\
\(P_i,B_i\) & Positive tests and their Boolean closure\\
\(\le_i,\sim_i\) & Preservation of positive tests and agreement on Boolean tests\\
\(h_j,G_j\) & Grade at index \(j\) and the cap on that grade\\
\(W_j\) & Well-founded measure of a \(j\)-request\\
\(K_j,C_j,D_j\) & Width, set of graded colors and ordered monoid of downsets\\
\(\Pi_j(u)\) & Downset of templates satisfied above \(u\)\\
\(R_{j,\alpha,t}\) & Closed relation at higher vector \(\alpha\) and grade \(t\) at \(j\)\\
\(\mathcal L_j(E)\) & Language of branches permitted by a template downset \(E\)\\
\bottomrule
\end{tabular}
\end{center}

\section{Comparisons on profinite words}\label{sec:1}

A finite family of Boolean tests partitions the words into cells.
If the cells meeting \(K\) fail to give a cover, some cell meets \(K\)
and every forbidden language. As we add tests, the words witnessing
this failure may change. Passing to the compact space of profinite
words will give us witnesses that work for all tests at once.

Let \(A\) be a finite alphabet, possibly empty. We begin with the
two classical bases, returning to the general finite basis in
Section~\ref{sec:finitebases}. At level zero we have

\begin{itemize}
\item \(B_0=\ST=\{\varnothing,A^*\}\) for the Straubing--Th\'erien hierarchy,
\item \(B_0=\DD=\{\varnothing,\{\varepsilon\},A^+,A^*\}\) for the dot-depth
hierarchy.
\end{itemize}

For \(i>0\) we write \(P_i=\Pol(B_{i-1})\) and \(B_i=\Bool(P_i)\).
Polynomial closure consists of finite unions of products
\[
L_0 a_1 L_1\cdots a_s L_s
\]
with letters as markers, gap languages in the given class and \(s\ge0\). The empty union is
allowed. The other usual basis for dot-depth, finite and cofinite languages, gives the same
positive levels. The first polynomial closure of DD contains singletons by using gaps equal
to \(\{\varepsilon\}\). It contains length thresholds by using universal gaps. A cofinite
language is the union of one such threshold with finitely many permitted shorter words.
Hence this first closure contains the finite/cofinite basis. Conversely the finite/cofinite
basis contains DD. Flattening nested marked products after distributing finite unions proves
idempotence of polynomial closure, so these inclusions give equality from \(P_1\) onwards.

Our input morphism \(\mu:A^*\to M\) is onto a finite monoid, recognizes every input language and
determines the alphabet of a word. The ST base itself identifies all words.

We may assume that the input automata are complete deterministic finite
automata (DFAs). Indeed, in the subset construction the state reached
after reading a word is exactly the set of possible endpoints, by
induction on length. The empty subset serves as a sink if reached.
In the presence of empty transitions we take their closure initially
and after each letter. The product action of a word on the state sets,
together with its set of letters, determines membership in every input
language. For \(m\in M\) we denote this letter set by
\(\operatorname{alph}(m)\). In particular it determines whether the
word is empty.

\subsection{The space and the tests}\label{sec:1.1}

Let \(W\) be the closure of the diagonal copy of \(A^*\) in the product of its finite
quotient monoids, one from each isomorphism class of quotient maps. This is a compact
metrizable monoid. Indeed, each coordinate is finite and discrete, and there are only
countably many multiplication tables and choices of generator images. A diagonal subsequence
stabilizes on every finite prefix of the coordinates. Agreement on the first \(r\)
coordinates gives a clopen congruence and these congruences form a neighborhood base. Finite
words are separated by singleton languages, recognized by their finite automata. We use the
extensions of finite morphisms and identify every regular language with its clopen
extension. Conversely every clopen is recognized by a finite product of coordinates, by
compactness. All references to words allow points of \(W\) unless finiteness is indicated.

Products of clopens are clopen. In fact the product is compact and finite words in the
factors are dense there, so the product is the extension of the regular concatenation.
Consequently cuts lift along convergence. If \(z_t\to xy\), one may take \(z_t=x_t y_t\)
with \(x_t\to x\) and \(y_t\to y\), by using smaller and smaller clopen neighborhoods. Two
cuts \(xy=uv\) are comparable. Either \(x=uz,\ v=zy\) or \(u=xz,\ y=zv\) for some \(z\).
Indeed, both cuts lift to the same approximating finite words. Along a
subsequence their order is fixed and the intervening factors converge
to a suitable \(z\). Factors of finite words are finite, by isolation
and density. We write \(x^\omega=\lim_{t\to\infty}x^{t!}\). In each
finite quotient a power sequence is eventually periodic. For large \(t\),
the exponent \(t!\) is beyond the preperiod and divisible by the period.
The power therefore stabilizes and equals its own square. We write
\(x^{\omega+1}=x^\omega x\).

For positive \(i\), let \(x\le_i y\) mean that every test in \(P_i\) true of \(x\) is true
of \(y\). Write \(x\sim_i y\) for mutual comparison, equivalently agreement on \(B_i\). At
zero both relations mean agreement on \(B_0\).

We give the closure details needed here. For a quotient-closed lattice \(C\) of regular
languages containing the constants, \(\Pol(C)\) is a quotient-closed lattice closed under
concatenation. Quotienting a marked product by a letter either consumes the letter in the
end gap or uses it as the end marker when the gap can be empty. Iteration gives word
quotients. With \(K/a=\{x:xa\in K\}\), closure under ordinary
concatenation follows from
\[
 KL=\left(\bigcup_{a\in A}(K/a)aL\right)\cup
 \begin{cases}L&\text{if }\varepsilon\in K,\\
 \varnothing&\text{otherwise.}\end{cases}
\]
For intersections we consider all interleavings of the two marker
lists, allowing markers with the same letter to coincide. Each original
gap imposes a condition on a product of new gaps and fixed markers.
For \(L\in C\), implication in all two-sided word quotients of \(L\)
preorders the words. There are only finitely many such quotients.
Mutual implication is a finite-index congruence and the order is compatible with
multiplication. Each principal upset is an intersection of quotients, hence belongs to
\(C\). For each successful tuple of gap classes in this finite quotient,
we can replace the classes by their principal upsets, by monotonicity.
The union over these tuples describes the product condition exactly.
The remaining intersections concern individual gaps and belong to \(C\).
Word quotients commute with Boolean operations. Both bases are
quotient-closed, so all the \(B_i\) are quotient-closed by induction.
The family of complements of a quotient-closed lattice is another such lattice. In particular for \(i>1\)
\[
 P_i=\Pol(\mathrm{co}\text{-}P_{i-1}).
\]
Indeed the right side contains \(B_{i-2}\), therefore \(P_{i-1}\), and already contains its
complements. It thus contains \(B_{i-1}\), which proves the equality using idempotence of
polynomial closure.

The following facts hold for every positive index. We include the power argument used in the
comparison calculus of~\cite[Section 2]{Li}.

\begin{enumerate}
\item The preorders are closed, multiplicative, and \(\le_i\) implies \(\sim_{i-1}\).
Closedness follows from clopen tests. Quotients give compatibility with finite translations,
and continuity gives it for all translations. The implication follows by using the
zero-marker tests.
\item If \(xy\le_i v\), one can write \(v=x'y'\) with \(x\le_i x'\) and \(y\le_i y'\).
Indeed, for finitely many true tests on each factor the concatenation
of the two intersections contains \(xy\), hence also \(v\). Compactness
of the space of cuts of \(v\) gives one cut for all tests.
\item If \(v\le_{i-1} w\), then
   \[
       w^{\omega+1}\le_i w^\omega v w^\omega.                 \tag{1}\label{eq:1}
   \]
It suffices to consider a marked product true on the left whose gaps
belong to \(\mathrm{co}\text{-}P_{i-1}\), or to \(B_0\) when \(i=1\).
These gaps are downward closed for \(\le_{i-1}\). We can therefore
replace a copy of \(w\) by \(v\) if the copy lies wholly in a gap.
We need the powers on both sides of this copy to have idempotent image.

Let \(s\) be the number of markers and \(q\ge1\) a common idempotent
exponent in a finite monoid recognizing the product. The product holds
on \(w^{(s+2)q+1}\). Among the \(s+1\) copies in positions \(aq+1\)
for \(1\le a\le s+1\), at least one contains no marker and lies in a
gap. For profinite \(w\) this follows by considering the corresponding
powers of finite words converging to \(w\). Along a subsequence the
unmarked index and the gap are fixed and all the gap cuts converge.
If the repeated word is empty, any indicated position in its empty
gap will do. Multiplicativity and downward closure now justify the
replacement. The two outside exponents \(aq\) and \((s+2-a)q\) are
positive multiples of \(q\), so their powers have the required image.
This proves \eqref{eq:1} in the recognizer.
\item For DD, singleton tests force every successor of \(\varepsilon\)
or of a single letter at a positive level to equal that atom.
For ST this holds for \(i\ge2\), since
\(B_1\) contains \(\{\varepsilon\}\). At \(i=1\) over ST, every word is above
\(\varepsilon\), and exactly words with \(a\) in their alphabet are above the letter \(a\).
This follows directly from the scattered-subword tests in \(P_1\).
\end{enumerate}

We use the quotient \(W/{\sim_i}\) with its induced partial order. It is compact metrizable
with closed order. Indeed the map of test truth values realizes it as a compact subspace of
a countable product of two-point spaces, with coordinatewise order.

\subsection{What it suffices to compute}\label{sec:1.2}

In the example \(K=\{a,ab\}\) the single test ``contains \(b\)''
already gives two Boolean cells, each missing one forbidden language.
In general, how can we tell whether some finite family of tests
suffices? A cover of \(K\) against \(L_1,\ldots,L_d\) is a finite family
from \(B_n\) whose union contains \(K\) and each of whose members
misses some \(L_i\). We claim that covering fails precisely when some
\(\sim_n\)-class meets \(K\) and every \(L_i\) in \(W\).

Indeed, clopenness ensures that a finite cover of \(K\) over \(A^*\)
also covers its extension in \(W\). Any member meeting the class
would contain it and hence meet every \(L_i\). Conversely, in the
absence of such a class, each tuple
in \(K\times\prod_{i=1}^d L_i\) disagrees on some positive test
(at zero, on a base test). Each disagreement is open. Finitely many of
them cover the compact product, even when it is empty. A Boolean cell
of these tests meeting \(K\) must miss some \(L_i\), since otherwise
we could choose a tuple in that cell. Restricting these cells to finite
words gives the desired cover. This also handles the empty list, since
the empty family covers only the empty language.

For \(n\ge1\) we are thus led to the following question about labels.
A nonempty \(S\subseteq M\) is \emph{pointlike} at \(n\) if some
\(\sim_n\)-class has a representative of each label in \(S\).
There are only finitely many ways to choose a label in each of the
given regions. Covering fails if and only if one such choice gives a
pointlike set. In particular, for the single forbidden language
\(A^*\setminus K\) the union of a cover must equal \(K\), so this
criterion also decides membership without shifting the level.

Equivalently, \(S\) is pointlike if every finite string of labels from
\(S\) occurs along a \(\le_n\)-increasing chain. Representatives of
one class can clearly be reused in any order. Conversely, given a
finite list of positive tests, consider a chain reading a listing of
\(S\) repeated more times than there are tests. Each test changes at
most once, so all tests are constant throughout some copy of the
listing. In the compact product \(\prod_{s\in S}\mu^{-1}(s)\), equality
of the truth values of a test is a closed condition. The constant
listings give the finite intersection property, hence one tuple
agreeing on all tests.

Nonpointlikeness is therefore recursively enumerable. The grammar
enumerates finite families of positive tests, and regular operations
decide whether any Boolean cell meets every requested fiber. A family
with no such cell certifies that \(S\) is not pointlike. It remains to obtain a finite
certificate for pointlikeness.

\subsubsection*{Level zero and the finite/cofinite convention}

At zero the ST partition has one cell, whereas for DD the candidate
cells are \(\{\varepsilon\}\) and \(A^+\). Whether one cell meets
every region reduces to reachability in the respective automata.

Over the alternative finite/cofinite basis a common class meets all the regions exactly when
they share a finite word or every region is infinite. Each finite word forms a singleton
class. Every nonfinite point has the same answers on finite and cofinite languages, and
every infinite regular language has a nonfinite limit point by compactness and isolation of
its finite words. Hence the two stated alternatives are exhaustive and sufficient.
Common-word existence is a product-automaton reachability test. Infinitude amounts to a
reachable cycle of positive length from which a final state is reachable, since such a cycle
can be repeated and any sufficiently long accepting run repeats a state.

\subsubsection*{Comparing the two covering problems}

Fix \(n\ge1\) and let \(\rho\) erase a fresh letter \(\#\).
Replacing each input language \(L\) by \(\rho^{-1}L\) amounts to
adding a loop on \(\#\) at each state. This transformation reduces
Straubing--Th\'erien covering to dot-depth covering at level \(n\).
Indeed, a cover pulls back under \(\rho\). Preimages of marked products use the same
markers and the preimages of their gaps, since no marker is \(\#\).
The trivial basis pulls back into the dot-depth basis.

For the converse, let \(\tau_t\) be the morphism sending each original
letter \(a\) to \(\#^t a\#^t\). For each language at dot-depth level
\(n\), its inverse image under \(\tau_t\) belongs to level \(n\) of
Straubing--Th\'erien for all sufficiently large \(t\).

\par\smallskip\noindent\textbf{Sharp padding at level one.}
For products with at most \(r\) markers, \(t\ge r\) suffices.
Since \(B_1\) over the trivial basis tests emptiness, we may restrict
attention to nonempty inputs. We may also omit products with an empty gap
language. When all markers are \(\#\), a match depends only on input
length and persists as the length increases. Indeed, an original
letter \(a\) lies in a gap. Replacing it by \(a\#^{2t}b\) encodes
insertion of \(b\) after \(a\) without disturbing any marker or gap
condition. The test thus gives a length threshold or the empty language.

Otherwise the original letters among the markers must occur as a
scattered subword. Consider one segment between these letters or at
either end. It has \(q\le r-1\) pad markers. Call a gap active if it
allows a nonempty word. Some gap must be active since the segment
has length at least \(t>q\). We claim that this suffices whenever
the segment has length at least \(2t\), with padding of length \(t\)
at both ends.

A gap has index equal to the number of pad markers preceding it.
Let \(0\le i_1<\cdots<i_h\le q\) be the active positions. We want
the \(d\)-th active gap to absorb the middle, with one pad in each
other active gap and all inactive gaps empty. The required lengths
of the two ends are
\[
              L_d=i_d+d-1,\qquad R_d=q-i_d+h-d .
\]
Some \(d\) has both lengths at most \(q+1\le t\). In fact
\(L_1,R_h\le q\), and for adjacent choices
\(R_d+L_{d+1}=q+i_{d+1}-i_d+h\le2q+2\), since the other
\(h-2\) positions lie outside that interval. Choose the first \(d\)
with \(R_d\le q+1\). If \(d>1\), the preceding inequality and
\(R_{d-1}>q+1\) give \(L_d<q+1\). Since \(L_d+R_d\le2q\),
the middle is nonempty.

All interior segments satisfy the length condition. An end segment
does too if it contains an unmarked original letter. Otherwise it is
just \(\#^t\), which we test directly. Once every segment has
an active gap, a failed end test simply requires an extra original
letter on that side of the scattered subword. These are finite unions of scattered-subword tests.

For sharpness, if \(0\le t<r\), the product
\(\#^t a(A\cup\{\#\})^*\) with empty gaps before and between
its \(t+1\) markers pulls back to the words beginning with \(a\).
Over \(\{a,b\}\) this language is outside the first Boolean level of
Straubing--Th\'erien. For every \(k\ge1\), the words \((ab)^k\)
and \((ba)^k\) have all the same scattered subwords of length at
most \(k\).

\par\smallskip\noindent\textbf{Higher levels.}
In fact every \(t\ge r\) works at every depth if each level-one
product in the expression has at most \(r\) markers. Higher products
may have any number. This restriction survives two-sided word
quotients by the letter-quotient argument of Section~\ref{sec:1.1},
which only removes markers or takes quotients of gaps.

For the induction step, the markers fall into groups according to
the letter blocks \(\tau_t(a)\) containing them. There are finitely
many choices of marked input letters and marker positions within
their blocks. For each choice the gaps within a block are determined.
Every other gap imposes a condition \(x\tau_t(w)y\in U\) on an
intervening word \(w\), with fixed end pieces \(x,y\) and a lower-level
language \(U\). The induction hypothesis applies to the corresponding
two-sided quotient at the same \(t\). We obtain a finite union of
marked products at the required level, also for zero markers.
Inverse images commute with Boolean operations. Since a dot-depth
cover is finite, a single \(t\) works for all its members. Pulling
the cover back along \(\tau_t\) now suffices. As \(\rho\tau_t\) is the identity, coverage and every
avoidance condition are preserved. The reduction itself never needs
to know \(t\).

\section{A finite positive certificate}\label{sec:2}

For \(n>0\), a certificate for pointlikeness must account for chains
of unbounded length. We allow a single row to describe arbitrarily
large finite trees and its justification to refer back to the list.
The main restriction comes from insertion at \(i>1\).
If \(b\le_{i-1}w\), a branch realized above \(b\) need not work above
\(w\) at index \(i-1\). We must retain the old witness \(w\) with all
its demands at that index. Only below \(i-1\) does agreement allow us
to move a branch.

The checker uses only the finite monoid and the proposed list.
Section~\ref{sec:3} proves soundness and
Sections~\ref{sec:4}--\ref{sec:9} prove existence for every pointlike set.

\subsection{Finite requests}\label{sec:2.1}

In our trees the edge indices belong to \(\{1,\ldots,n\}\) and never
decrease along a downward path. This allows us to describe the tree
recursively, placing a grade at the root of each successive request.
Trees are finite, nonempty and rooted, with children optionally ordered.
A forest is a finite list of trees, possibly empty.

\begin{itemize}
\item An \((n+1)\)-request is a single vertex carrying a monoid label.
\item A \(j\)-request consists of a nonempty tree of \(j\)-edges with a \((j+1)\)-request at
each vertex, its root identified with that vertex. The root of the
whole tree carries an additional nonnegative integer \(h_j\).
The tree before adding the higher edges is its \(j\)-skeleton.
\item A \(j\)-branch is the same as a \(j\)-request with the root grade \(h_j\) omitted. It
is what hangs from an incoming edge of index \(j\).
\end{itemize}

Thus the overall root of a \(1\)-request has one grade at each positive index. A vertex
reached by an edge of index \(j\) has just the grades of indices strictly larger than \(j\).
Its local higher request is obtained by retaining only its outgoing edges of indices greater
than \(j\) and their subtrees. An isolated skeleton root is allowed. We also describe a
\(1\)-request as a root with index-\(j\) forests for \(1\le j\le n\).

Realization assigns a word of the prescribed label to every vertex, with the parent
\(\le_j\) the child on every \(j\)-edge. Grades have no constraint on the words. They
control the proof of realizability.

\subsection{Safe changes of grades}\label{sec:2.2}

We write \(R'\preceq_j R\) for the following relation on \(j\)-requests
with identical trees, edge indices and monoid labels. At \(n+1\) it is
equality. At \(j\le n\) the local higher requests must be related by
\(\preceq_{j+1}\) at \emph{every} skeleton vertex, including the root,
and one of the following conditions must hold.

\begin{itemize}
\item All grades of indices \(>j\) everywhere in the request stay unchanged and \(h'_j\le
h_j\).
\item The vector
  \[
       (\max h_n,\max h_{n-1},\ldots,\max h_{j+1})           \tag{2}\label{eq:2}
  \]
strictly decreases lexicographically. Each maximum is over all occurrences of that grade in
the entire request. In this case \(h'_j\) is unrestricted.
\end{itemize}

The empty vector never strictly decreases. A transfer of a \(j\)-branch
allows a change by \(\preceq_{j+1}\) separately at \emph{every} vertex
of its \(j\)-skeleton. There is no grade \(h_j\) to compare at the
branch root. In particular, transfer permits the identity. The
second clause of the relation is needed when the only large grade is on a branch of small
depth.

\subsection{Regular permissions}\label{sec:2.3}

A row consists of a label \(m\), a grade vector \((h_n,\ldots,h_1)\) and one language
\(L_j\) of \(j\)-branches per index. A request is supported by a row if its root label and
grades agree and every root branch belongs to the appropriate language. Thus a row permits
any finite list of its permitted branches at once. There is no requirement that their
representations in a finite automaton coincide. It is the word at their common root that
must coincide.

For clarity the following finite format suffices for all branch languages. A state of sort
\(j\) specifies a label, grades \(h_n,\ldots,h_{j+1}\), and, for each \(k\ge j\), a set of
allowed successor states of sort \(k\). A set of initial states of sort \(j\) accepts the
branches that admit a state assignment obeying these requirements, one successor choice per
child. A cycle in a description allows arbitrary finite unfoldings. Equivalent copies of
states may be used freely.

For languages of branches of the same sort, \(L\odot N\) consists of the pointwise products
of members on the same tree with the same grades. The label at a vertex is multiplied in the
indicated order. This product is associative. A grammar for it uses pairs of states with
equal grades, the multiplied label, and compatible successor pairs. Ordinary inclusion of
these languages refers to all finite branches, including trees with repetitions.

\subsection{The list and its rules}\label{sec:2.4}

A certificate consists of a finite ordered list \(\mathcal T\) of
rows and a justification for each row by one of the rules below.
Ordinary premises precede the row they justify. The support tests in
the atom and insertion rules may refer to \emph{any} row of
\(\mathcal T\), including the row under consideration.

\par\smallskip\noindent\textbf{Atoms.} An atom \(w\), either
\(\varepsilon\) or a letter, gives a row with \(m=\mu(w)\) and arbitrary
root grades. At every index where \(w\) is its only successor by
Section~\ref{sec:1}, all labels throughout every permitted branch must
equal \(m\). For ST at index 1, each \(D\in L_1\) must satisfy two
conditions. The alphabet of its root label must contain every letter
of \(w\), and some grade \(h_1\) must turn \(D\) into a \(1\)-request
supported by \(\mathcal T\), with all other data unchanged.

\par\smallskip\noindent\textbf{Weakening and promotion.} The new row
has the same label \(m\) as an earlier row and a lexicographically
equal or larger root grade vector. At each index its language may be
any sublanguage of the earlier one. Grades inside the retained branches
are unchanged.

\par\smallskip\noindent\textbf{Products.} Two earlier rows with the same
root grade vector yield a row with that vector and the product of their
root labels. At each index its language may be any sublanguage of the
corresponding \(\odot\)-product.

\par\smallskip\noindent\textbf{Insertion at \(i\).} The premise is
an earlier row \(r\) with \(m^2=m\) and
\[
                 L_j\subseteq L_j\odot L_j\qquad(1\le j\le n).          \tag{3}\label{eq:3}
\]
The rule is parametrized by a regular language \(Z\) of \(i\)-branches
in the same format. The new row has the same label and root grades of
indices \(>i\) as \(r\), a strictly larger \(h_i\) and arbitrary lower
root grades. Its languages are sublanguages of \(L_j\) for \(j\ne i\)
and of \(L_i\odot Z\odot L_i\) for \(j=i\). The side condition on \(Z\)
depends on the predecessor index.

\begin{itemize}
\item For \(i=1\), every \(D\in Z\) must have a root label agreeing
with \(m\) on \(B_0\). For each such \(D\) there must be some grade
\(h_1\) for which the resulting request is supported by \(\mathcal T\).
\item For \(i>1\), for \emph{every} \(D\in Z\) and \emph{every}
\(1\)-request \(R\) supported by \(r\), there must exist a join of the
following form supported by \(\mathcal T\). The join contains all of
\(D\), including its existing grades, with its root \(b\) as the new
root. An edge \(b\to w\) of index \(i-1\) leads to the former root
\(w\) of \(R\). At \(w\) the grades \(h_n,\ldots,h_i\) and all branches
of indices \(\ge i-1\) remain unchanged. The branches of indices
\(j<i-1\) move from \(w\) to \(b\). For the given pair \(D,R\) we may
choose the new grades of indices \(i,\ldots,1\) at \(b\) and a transfer
as in Section~\ref{sec:2.2} for each moved branch.
\end{itemize}

The edge \(b\to w\) is directed from the middle word to the word that will be powered. In
particular, the branches of index \(i-1\) still hang from \(w\).

For example, for insertion at \(i=3\) the old \(2\)-branches
must stay on \(w\). Its \(1\)-branches move to \(b\), and at \(w\)
only the grades of indices at least \(3\) remain. Thus the check
couples one retained \(2\)-branch to all the other demands at \(b\).

The two words of our covering example explain the strict cutoff.
In ST, \(a\le_1 ab\). A child realized by \(a\) can hang from \(a\)
but cannot serve above \(ab\), since it fails the test ``contains \(b\)''.
To use a moved child back at the old root we need the reverse comparison.
Agreement gives it below \(i-1\), and the example shows how it can fail
at \(i-1\) itself.

\par\smallskip\noindent\textbf{Query.} For a nonempty \(S\subseteq M\) require a row whose
\(L_n\) contains every single path with labels from \(S\) and edges of index \(n\). There
are no grades on such branches.

\subsection{Why the tests are finite}\label{sec:2.5}

Both input and output trees must have support, so the grades in the
list and grammars suffice. The vertex records, including incoming edge
indices, thus form a finite alphabet. With children grouped by edge
index, we retain at each vertex the states matching its sort, label
and grades for which every child admits at least one allowed state of
the corresponding edge index. This conjunction over siblings
needs only finite memory. The resulting deterministic bottom-up
evaluation gives complementation and reduces inclusion to reachability
of a failing root state.

For the test involving \(D,R\), the joined shape with a distinguished
edge \(b\to w\) encodes the input pair. The original lower grades on
\(w\) are known from \(r\). The branches
with index \(<i-1\) now at \(b\) belong to the old input \(R\), and those with index \(\ge
i\) at \(b\) belong to \(D\). Hence recognition of the input pair on this shape is regular.
On this shape the relation between input and output annotations is
also regular. Transfer uses only the recursive flags of
Section~\ref{sec:2.2}, equality flags and maxima of grades in both
annotations, all computed from the two local records and the child
summaries. Intersecting with the
support test for the output and projecting away its annotation by
nondeterminism gives exactly the pairs admitting a supported join.
The rule asks for inclusion of the entire input language in this
projection. The single-branch tests and the query are special cases
of the same finite operations. Finite unranked trees can be encoded by first child and next
sibling, or one can close a finite set of child summaries under adjoining one more child.
Thus even the universal tests in the rules terminate.

\section{Soundness of cyclic references}\label{sec:3}

Induction on the row number would suffice for the ordinary premises
of Section~\ref{sec:2}.
It fails for the support tests, since the supporting row may come
later. Nor does the number of vertices suffice: preparing the old
request may require several factor branches of the same shape, and the
join retains the old root below the new one. We shall measure a
request by the demands along its paths and use the row number only
to break ties.

\begin{proposition}\label{res:3.1}
Every finite request supported by a row of an accepted list has a realization. This holds
also for lists checked without the query. In particular, passage of the query implies
pointlikeness.
\end{proposition}

\subsection{A well-founded measure}\label{sec:3.1}

We order finite multisets over a well-order by comparing multiplicities
at the greatest entry where they differ, with the greater multiplicity
giving the greater multiset. This is a well-order, by representing
the multiset as a sum of decreasing powers of \(\omega\) whose exponents index the entries.
Replacing one entry by any finite number of strictly smaller ones strictly decreases a
multiset. Decreasing other entries weakly is allowed at the same time.

Let \(W_{n+1}=0\). Each vertex of the \(j\)-skeleton of a \(j\)-request
inherits the weight \(W_{j+1}\) of its local higher request. Let \(A_j\)
be the largest multiset of these weights on a skeleton path starting
at the root, including the root. Our measure, ordered lexicographically, is
\[
         W_j=(A_j,\ \max h_n,\ldots,\max h_{j+1},\ h_j).             \tag{4}\label{eq:4}
\]
The middle vector is exactly \eqref{eq:2}. The orders are well-founded by downward induction
on \(j\). Labels from \(M\) play no role.

For example, let \(n=4\) and take a \(2\)-request with two 2-children. One has a \(4\)-edge
to a leaf. The other has no children and has \(h_4=2\). Give all remaining grades value
zero. The first child has the larger \(W_3\), since its \(W_4\) starts with the multiset
\([0,0]\), compared with \([0]\) at the other child. Lowering the 2 to 1 leaves \(A_2\)
unchanged. The maximum of \(h_4\) falls, so a reset of \(h_2\) is safe. If \(h_4=2\) also
occurred at the root, this argument would fail. This explains the position of the maxima
between the path multiset and the root grade.

We record how the measure behaves when we trace a rule back to its premises.

\begin{enumerate}
\item A change allowed by \(\preceq_j\) does not increase \(W_j\).
Indeed, by induction every path multiset changes weakly downward.
If the largest is unchanged, the remaining coordinates give the assertion.
\item Duplicating whole branches at a root, with identical grade data but possibly different
monoid labels, leaves all the corresponding maxima unchanged. Deleting some branches weakly
decreases the measure. This follows by induction because a duplicated path contributes no
new maximum. The same holds when any of the original branches are replaced by one or more
copies on the same shape and grades.
\item If the local higher weight at the skeleton root decreases strictly, and every other
entry on each new path is weakly bounded by the corresponding entry on an old path, the
primary coordinate decreases strictly. This remains true when the root is replaced along
every path by two vertices whose individual weights are both strictly smaller. In fact each
resulting path is strictly below some old path, and there are finitely many new paths.
\item Tracing a strict lexicographic promotion of the root backwards decreases \(W_1\). At
the highest changed index the higher data agree and the grade decreases. At each lower index
item 3 propagates the decrease, irrespective of the lower root grades.
\end{enumerate}

Suppose there is a nonrealizable supported request. Among those of
least \(W_1\), choose one with the earliest supporting row. Thus a
strictly smaller measure allows us to appeal to the whole list,
whereas a weak decrease suffices for a strictly earlier row.

For an atom the constant word \(w\) realizes every part subject to
the singleton condition. In the ST exception each \(1\)-branch with
its supplied grade has smaller measure, since every path has lost
the original root entry. It therefore has a realization, and the
alphabet condition puts its root above \(w\) by Section~\ref{sec:1}.
Weakening and promotion reduce to the earlier row by item 4 or equality.
For a product, \(\odot\) splits every branch on the same shape and
grades. The two earlier rows give realizations whose vertexwise product
works by multiplicativity of the comparisons.

\subsection{Powers with one common word}\label{sec:3.2}

It is important to split whole branches before powering. For example, on nonempty unary
words the parity labels form a group \(\{e,s\}\) with \(s^2=e\). The set is idempotent under
setwise multiplication, yet an idempotent power of an odd word loses the label \(s\).

In an insertion write \(r\) for the old row and \(L_j\) for its permissions. By
\eqref{eq:3}, any permitted branch factors into a pointwise product of any prescribed
positive number of permitted branches on exactly its shape and grades,
by splitting one factor at a time. The point is to realize all these
factorizations at powers of \emph{one} old word.

For each required branch and each positive integer \(q\), consider a
splitting into \(q\) factors. Even as \(q\) varies, only finitely many
factor labelings occur, since the shape and grades are fixed. One
sibling for each distinct labeling of each branch therefore gives a
finite old request supported by \(r\). If the request has a realization with
root \(w\), multiplication yields the required branch above \(w^q\) for
every \(q\), with exactly the prescribed labels. For \(q=t!\) or
\(t!+1\) as required, compactness gives a common converging subsequence
for the finitely many branches and vertices. Closedness preserves all
comparisons in the limit. We obtain the branches at \(w^\omega\) or
\(w^{\omega+1}\) as needed, both roots having label \(m\).

The same argument works when this old request is the part at \(w\) of a joined request in
the side condition. In that case some transferred branches may have different grades. Only
their labels, shapes and comparisons are used in actual multiplication. If \(b\le_{i-1}w\),
then \(b\sim_j w\) for \(j<i-1\), so a moved branch realized above \(b\) can be used above
\(w\). All the powers in a single block therefore use one word \(w\), even for the moved
branches.

\subsection{Insertion at the bottom}\label{sec:3.3}

Let \(i=1\). Each new \(1\)-branch splits across \(L_1,Z,L_1\).
The list supports its middle branch with the supplied root grade.
Deletion of the original skeleton root strictly decreases the measure,
so each middle branch has a realization with some root \(v\).
For both flanks of all these branches and all unchanged higher
branches, Section~\ref{sec:3.2} gives a single old request. Duplication
and the smaller old grade leave its measure no larger than the
original one. The earlier row thus gives a realization with root \(w\).

The new root will be \(w^{\omega+1}\). For each designated branch
the base test gives \(v\le_0 w\), whence
\[
       w^{\omega+1}\le_1 w^\omega v w^\omega.
\]
The two flanks are available above the two copies of \(w^\omega\).
The product of the three branch realizations therefore serves above
the new root by transitivity. All unchanged higher branches are already
available there.

\subsection{Insertion at a positive predecessor}\label{sec:3.4}

Let \(i>1\). If there is no \(i\)-branch at the root, the earlier row suffices by tracing
back the root grade change. Otherwise, for the \(t\) such branches
we form \(t\) blocks. The branch numbered \(k\) has a splitting across
\[
          L_i^{\odot k}\ \odot\ Z\ \odot\ L_i^{\odot(t-k+1)}.
\]
This is possible by \eqref{eq:3} and the rule. The two factors adjacent to its middle are
its internal flanks in block \(k\). In every other block the branch has a single old factor.
Each branch of any other index splits across \(t\) old factors of
the corresponding language.

Fix block \(k\) with designated middle \(D\). The internal flanks,
the other old factors for this block and the repetitions of
Section~\ref{sec:3.2} form an old request \(R\). The side condition
supplies a supported join, possibly using the whole list.

\par\smallskip\noindent\textbf{Strict decrease.} Compare the local \(i\)-requests at the new
middle root \(b\) and at the old root \(w\) separately with the original \(i\)-request.

\begin{itemize}
\item At \(b\) the \(i\)-skeleton is the selected branch without the original parent. Each
path has lost its original root weight and otherwise has its old higher weights. Its primary
coordinate is strictly smaller, whatever \(h_i\) was supplied.
\item At \(w\) the old factors are copies on the original shapes with unchanged inner
grades. Repetitions preserve the maxima in \eqref{eq:4}. The root grade \(h_i\) has strictly
decreased. Hence the local weight is strictly smaller.
\end{itemize}

Every maximal path in the \((i-1)\)-skeleton begins with \(b,w\) in
place of the former root. A proper prefix cannot give a larger multiset,
since extending it only adds entries. The inherited \((i-1)\)-branches
keep all their weights up to repetition. Thus item 3 gives a strict
decrease of \(W_{i-1}\). At each \(j<i-1\) in turn, the root's local
higher weight has strictly decreased, and on every moved \(j\)-branch
the other local higher weights have changed weakly downward by item 1.
Item 3 applies again. Hence \(W_1\) decreases strictly for the entire
join, including all power demands.

By minimality the join has a realization. Its words \(v,w\) at \(b,w\)
satisfy \(v\le_{i-1}w\). With block root \(w^{\omega+1}\), the
designated branch follows from
\[
                 w^{\omega+1}\le_i w^\omega v w^\omega
\]
by using its two powered flanks and its middle tree at \(v\). Every
other factor, including each lower one, is available above the block
root by Section~\ref{sec:3.2}. Since all blocks use the same original
shape, their realizations multiply in order. The root has label
\(m^t=m\) and each other label is the one prescribed by the splitting.
This contradicts the choice of our counterexample.

If the query test holds, place any finite string over \(S\) on a single \(n\)-branch of the
indicated row. The claim gives its increasing chain. Section~\ref{sec:1.2} proves
pointlikeness. \qed

\section{A finite enlargement lemma}\label{sec:4}

The two-precision method of~\cite[Proposition 4.1]{Li} uses
\(H=|B\times D|\). In our fixed-level application~\cite{PW} this gives \(H=|M\times D_2|\).
Here we prove an ordered-monoid form in which the number of stages depends only on the last
coordinate. The other coordinates may still affect the precision of approximation and the
height of a factorization forest. Separating these dependencies is what will give the
width-independent bound of Section~\ref{sec:7.3}.

Why is an enlargement needed at all? On the one-letter alphabet let
\(P(x)\) be \(0\) for finite words and \(1\) otherwise, with maximum
as product on \(D=\{0<1\}\). This is multiplicative since factors of
finite words are finite, and the upper conditions are closed since
finite words are isolated. Starting with the generator \(a\) and a
trivial auxiliary monoid \(B\), closed generation gives only the value
\(0\) at \(a^\omega\). Yet \(P(a^\omega)=1\). The first enlargement
below recovers this value at the idempotent \(a^\omega\).

In general, let \(B\) be a finite monoid and \(D\) a finite ordered
monoid with multiplication compatible with the order. Let \(P:W\to D\)
be multiplicative, with \(d\le P(u)\) closed in \(u\) for each \(d\).
We do not require preservation of the identity. For compact
\(F\subseteq W\times B\), write \(\langle F\rangle\) for the closure
of its nonempty finite products. Generation in the following definition
includes topological closure and downward closure in the last coordinate.

\begin{itemize}
\item \(R_0\) is generated by \((u,b,d)\) with \((u,b)\in F\) and \(d\le P(u)\).
\item \(R_{t+1}\) is generated by \(R_t\) together with
  \[
                  (p,b,E P(p) E)
           \quad\text{for idempotent }(p,b,E)\in R_t.            \tag{5}\label{eq:5}
  \]
\end{itemize}

In a finite ordered coordinate, taking the downward closure of a compact semigroup preserves
compactness and the semigroup property. All triples satisfy \(d\le P(u)\), including the new
triples since \(p\) is idempotent. When \(B\) is ordered we may also allow decreases in
\(B\) throughout.

For an ideal \(I\subseteq D\) let \(\lambda(I)\) be the maximum
number of distinct members of a chain of principal two-sided ideals
\(DxD\) with \(x\in I\). We set \(\lambda(\varnothing)=0\).

\begin{lemma}\label{res:4.1}
With \(H=\lambda(D)\le |D|\),
\[
              (u,b)\in\langle F\rangle
        \quad\Longrightarrow\quad (u,b,P(u))\in R_H.             \tag{6}\label{eq:6}
\]
If decreases in \(B\) are allowed, the conclusion extends to the corresponding downward
closure of \(\langle F\rangle\).
\end{lemma}

\subsection{Two precisions}\label{sec:4.1}

A certificate will have to do two things. It must supply a witness
close to the given word, and its last coordinate must dominate the
values of \(P\) throughout a neighborhood of that word. The two
neighborhoods play different roles when we multiply certificates.

We write \(x\equiv_N y\) for agreement in the \(N\)-th of a nested
sequence of finite clopen congruences forming a neighborhood base.
A pair \((b,E)\) certifies \(u\) at stage \(t\),
precision \(N\), threshold \(L\) if some \(v\equiv_N u\) has
\((v,b,E)\in R_t\) and every \(w\equiv_L u\) has \(P(w)\le E\).
Thus we may raise the stage or threshold, or lower the precision.
We shall need three uniform choices of neighborhoods.

\begin{enumerate}
\item Given \(L\) and a finite arity bound, some \(L'\ge L\) recognizes
all products of at most that many classes of \(\equiv_L\), since these
products are clopen and finite in number. A word \(L'\)-close to a
specified product thus splits into factors \(L\)-close to the given ones.
\item Given \(N\), a common threshold \(L\ge N\) suffices at stage zero
for every \((u,b)\in F\) with first color \(b\). Otherwise a sequence
of counterexamples with thresholds tending to infinity has a subsequence
converging to \((p,b)\in F\). Finiteness and the closed upper conditions
give \(P(w)\le P(p)\) throughout a neighborhood of \(p\). Thus \((b,P(p))\) certifies all sufficiently late terms with witness
\(p\), a contradiction.
\item Given \(t,N\), some \(d\ge N\) has the following property. Suppose \(u^2\equiv_d u\)
and \(v\equiv_d u\) has \((v,b,E)\in R_t\) for an idempotent pair \((b,E)\). There is an
idempotent \(p\equiv_N u\) with \((p,b,E)\in R_t\) and \(P(w)\le P(p)\) for every
\(w\equiv_d u\). Indeed, in a sequence of counterexamples with
\(d\) tending to infinity we may pass to constant colors and a common
limit \(p\) of \(u,v\). Idempotence at increasing precisions makes
\(p\) idempotent, and closedness gives \((p,b,E)\in R_t\). The
neighborhood observation in item 2 then gives the assertion for all
sufficiently late terms.
\end{enumerate}

\subsection{Induction on a two-sided ideal}\label{sec:4.2}

A single stage may correct many disjoint factors. To bound the number
of successive stages we track the ideal containing the corrected
colors. For an ideal \(I\) let \(I^-\) be the union of \(DgD\) over idempotents
\(e,g\) with \(e\in I\), \(e<g\) in the compatible order and \(g=ege\).
The correction goes strictly down in Green's \(\mathcal J\)-order,
so \(DgD\subsetneq DeD\). To see this, suppose \(e\in DgD\).
Since \(g=ege\), multiplying a factorization of \(e\) through \(g\)
on both sides by \(e\) expresses
the identity of \(eDe\) as a product with factor \(g\). In a finite
monoid every factor of such a product is a unit. A right inverse makes
left multiplication surjective and hence injective, giving a left
inverse as well, and cancellation gives the assertion successively
for all factors. A unit weakly above the identity in a compatible
order equals the identity by taking successive powers, contrary to \(e<g\).

Let \(\delta(I)\) count the iterations of \(I\mapsto I^-\) with nonempty
output before the first empty output. Write \(\lambda_e(D)\) for the
maximum number of ideals in a chain of distinct principal two-sided
ideals generated by idempotents. Then
\[
  0\le\delta(D)\le\lambda_e(D)-1\le\lambda(D)-1 .
\]
Indeed, a sequence of \(k\) nonempty outputs gives \(k\) pairs
\((e_s,g_s)\) with \(e_{s+1}\in Dg_sD\), by tracing the last pair
backwards. The ideals of \(e_1,\ldots,e_k,g_k\) form the required strict chain.
In particular \(I^-\subsetneq I\) for nonempty \(I\), since a
nonempty fixed point would allow arbitrarily long chains.

\par\smallskip\noindent\textbf{Induction statement.}
Given \(I,t,N\) there exists \(d\ge N\) such that for each \(L\ge d\)
there is a common output threshold for every nonempty finite product
of blocks certified at \((t,d,L)\) with second colors in \(I\).
The product has a certificate at stage \(t+\delta(I)\), precision
\(N\), with the product first color.

The assertion is vacuous for the empty ideal. A correction may cost
one stage, so when \(I^-\ne\varnothing\) we first invoke the induction
hypothesis on \(I^-\) at stage \(t+1\) with precision \(N\). It gives
an input precision \(N_1\), and \(\delta(I)=1+\delta(I^-)\). When
\(I^-=\varnothing\) we set \(N_1=N\). Item 3 of
Section~\ref{sec:4.1} at \(t,N_1\) now gives \(d\). Thus the order is
\[
 (I,t,N)\ \longmapsto\ N_1\ \longmapsto\ d\ge N_1
 \quad\text{and then, for each } L\ge d,\quad L^*\ge L,
\]
where \(L^*\) denotes the final output threshold. This lets a correction
lose precision from \(d\) to \(N_1\) without impairing the induction.

\par\smallskip\noindent\textbf{Where a correction is needed.}
Simon's factorization forest theorem~\cite{Simon} gives a tree for
the input sequence over the finite monoid
\[
                         B\times D\times (W/{\equiv_d}).
\]
Leaves are the given blocks. Nodes are binary or have children all of one and the same
idempotent value. There is a common height bound \(a\) independent of the word. Here a leaf
has height zero. Section~\ref{sec:4.3} supplies a proof of the form used here.

An unchanged block has its original product colors and a certificate at stage \(t\),
precision \(d\). At binary nodes two entirely unchanged children combine into one unchanged
block, with a uniform threshold increase by item 1. At a homogeneous node consider a
consecutive run of at least three entirely unchanged children, with common pair \((b,E)\)
and common congruence value idempotent. Write the run as \(u=xmy\) with its two end children
\(x,y\). Its value in the finite monoid is again the common value. By item 1 at arity three,
all sufficiently close words split as \(x'm'y'\) with
\[
             P(x'),P(y')\le E,\qquad m'\equiv_d u.
\]
The product of the witnesses certifies the run unchanged if
\(P(x'm'y')\le E\) throughout this threshold class. Otherwise that
same product supplies the witness at precision \(d\) in item 3.
Enlargement at the resulting idempotent \(p\) gives the pair
\((b,G)\), where \(G=E P(p) E\), at stage \(t+1\) and precision
\(N_1\). This pair works throughout the threshold class because
\(P(m')\le P(p)\) and hence \(P(x'm'y')\le G\). Now \(E\le P(p)\)
and \(E^3=E\) give \(E\le G\), and the value that escaped \(E\)
makes the inequality strict.

This is exactly a correction counted above. We have \(G=EGE\)
and \(G\) is idempotent. Indeed \(G=GE\le G^2\) since \(E\le G\),
and \(G^2\le EP(p)^3E=G\) since \(E\le P(p)\) and \(P(p)^2=P(p)\).
Thus \(G\in I^-\). When \(I^-\) is empty an escape is impossible
and no stage is spent. Runs of length one or two use ordinary
multiplication. In the example of \(a^\omega\) the change from \(0\)
to \(1\) accounts for the single stage \(\delta(D)=1\).

\par\smallskip\noindent\textbf{Grouping the corrected blocks.}
A node inherits the partitions of its already partitioned children.
Each maximal run of entirely unchanged children contributes one block
by the preceding construction. At a binary node with a partitioned
child there is at most one entirely unchanged child. At height \(s\)
a node is either unchanged or has replacements, with
initial and final strings of unchanged blocks of length at most \(s\) and interior strings
of length at most \(2s\). Indeed an initial or final string gains at most one run, and two
end strings from adjacent partitioned children can meet with at most one intervening run.
These bounds also hold for binary nodes. Thresholds can be increased uniformly once per
height by item 1, since the unbounded run used only a split of arity three.

When the root is entirely unchanged the assertion follows at once.
Otherwise each interior string can be divided between its two
neighboring replacements with at most \(a\) blocks going to either one.
The two end strings belong to their nearest replacements. Each group
therefore contains a replacement and has at most \(2a+1\) blocks.
The product of each group has second color in \(I^-\) since \(I^-\)
is an ideal.
One more threshold increase of bounded arity gives precision \(N_1\)
at stage \(t+1\), exactly the hypotheses for induction on \(I^-\).

To deduce the lemma, let \(I=D\) and \(t=0\). For each desired
precision \(N\), item 2 at the required input precision provides a
common input threshold. Thus for \((u,b)\in\langle F\rangle\) a finite
product approximating \((u,b)\) at the output threshold has first
color \(b\) and a certificate dominating \(P(u)\). Since the threshold
is at least \(N\), its witness is \(N\)-close to \(u\). Downward closure
allows us to replace the last coordinate by \(P(u)\). Letting \(N\)
increase gives \eqref{eq:6} by closedness already at \(\delta(D)\),
hence also at \(\lambda(D)\) by retention.

If the \(B\)-coordinate admits decreases, the stages just constructed
without these decreases lie in the enlarged stages by induction, and
downward closure supplies the smaller \(B\)-colors. This finishes the proof of
Lemma~\ref{res:4.1} subject to the following finite-height argument. \qed

\subsection{The bounded-height factorization used above}\label{sec:4.3}

We give a proof of the needed factorization forest theorem of Simon with a coarse bound. Let
\(N\) be a finite monoid of size \(m\). For \(p=a t\) with \(NpN=NtN\), we have \(Np=Nt\).
Indeed \(t=bpc=ba t c\), hence \(t=(ba)^k t c^k\) for every \(k\ge1\). Taking \(k\) with
\((ba)^k\) idempotent gives \((ba)^k t=t\), exhibiting \(t\in Np\). The right-ideal analogue
follows by reversing multiplication.

For a nonempty sequence of product \(s\), we induct on the number of
elements \(x\) with \(NsN\subseteq NxN\). Every nonempty factor has
product weakly above \(s\) in this order. At each step our next block
is the shortest remaining nonempty prefix whose product generates the
same two-sided ideal as \(s\), until no such prefix remains. There is
at least one block. By minimality, deleting the last letter of each
block leaves either an empty sequence or a product strictly above \(s\).
The same strict inequality holds for any nonempty remainder. Induction
applies to these pieces, and restoring each deleted letter costs at
most one binary node.

For the sequence of complete blocks, every nonempty interval product has the same two-sided
ideal as \(s\). It is above \(s\) as a factor and below any one of its blocks. Color each
internal cut of this sequence by its prefix and suffix products \((P,Q)\) in the whole
sequence. Between two cuts of the same color the product \(t\) satisfies \(Pt=P\) and
\(tQ=Q\). Since \(P,Q,t\) have the same two-sided ideal, the preceding paragraph on
one-sided ideals gives \(t=xP=Qy\). Thus \(t^2=t\). Any other such product \(t'\) at that
color satisfies \(t't=t'\) by \(t'=x'P\), and \(t't=t\) by \(t=Qy\). All are the same
idempotent.

Within any interval we induct on the number of distinct internal cut
colors, using their original values. With none there is just one block.
Otherwise cutting at every occurrence of one color removes that internal
color from each piece. All pieces strictly between the first and last
selected cuts have the same idempotent product, so two or more such
pieces combine at one homogeneous node. The two end pieces require at
most two further binary nodes. This costs at most \(3m^2\) levels over
the complete blocks and one more binary node for any remainder. The
original induction gives height at most \(m(3m^2+2)\), as required.

\section{Finite carriers and their restrictions}\label{sec:5}

The enlargement lemma bounds the number of stages in terms of the
last ordered coordinate alone. What should this coordinate record for
a tree of comparisons? We need finite data that permit arbitrarily
large branches and still allow each entire branch to split under
multiplication. We construct these data to prove existence. The
certificate itself can be enumerated directly as in Section~\ref{sec:2}.

\subsection{Grids, colors and templates}\label{sec:5.1}

A grid fixes positive integers \(K_j\) and nonnegative grade caps \(G_j\) for \(1\le j\le
n\). Width \(K_j\) bounds the \emph{total number of vertices in a template}. It puts no
bound on the size of a request. Tree shapes are taken up to isomorphism
and can be represented by parent arrays with parents preceding children.
We define finite sets \(C_{n+1},C_n,\ldots,C_1\) recursively. All
orders on finite monoids below are compatible with multiplication.

The initial set \(C_{n+1}=M\) has the equality order and empty grade vector. At step \(j\), a
template is a finite rooted tree of at most \(K_j\) vertices with each vertex marked by a
nonempty set of \(C_{j+1}\)-colors. A weak map of trees sends a child to the same vertex as
its parent or to a descendant of that vertex. It can send the root anywhere and can identify
siblings. A template \(T\) is below \(U\) if there is a weak map from \(T\) to \(U\) such
that each color at each source vertex is below some color at its image. Write \(D_j\) for
all downsets of templates for this preorder, ordered by inclusion. The empty downset is
allowed.

A \(C_j\)-color is
\[
                 (a,E,h),\qquad a\in C_{j+1},\quad E\in D_j,
                             \quad 0\le h\le G_j .
\]
Its grade vector appends \(h=h_j\) to that of \(a\), and its label
is that of \(a\). Comparison and multiplication are defined only at
equal vectors. Comparison uses the order on \(a\) and inclusion on
\(E\), and multiplication acts coordinatewise, retaining the vector.
Thus at a fixed vector the underlying monoid is
\[
                 B^{\mathrm{col}}_j=M\times D_n\times\cdots\times D_j .
\]
Here \(B^{\mathrm{col}}_{n+1}=M\). The superscript distinguishes
these finite monoids from language classes.

The product of two downsets in \(D_j\) is generated by pairs of
templates of the same shape, one from each downset. Each vertex of the
product carries all products of colors of equal vectors at that vertex.
A pair contributes only if every resulting color set is nonempty.
Equivalently, membership of a template \(T\) can be witnessed on
\emph{exactly its shape}, with every indicated color of \(T\) below
a corresponding product. Indeed, a weak map into a product pulls both
factors back to the shape of \(T\), and the pulled-back templates
belong to the original downsets.

This equivalence proves associativity. For three factors on the test shape the requirement
is coverage by triple products of common grade vector. An intermediate decrease can be
removed by monotonicity and retaining the equal grade vector. Conversely the triples
themselves supply the intermediate products, with a nonempty choice at every vertex. The
unit is generated by the one-vertex template carrying the units of all vectors of
\(C_{j+1}\). It can be copied onto every shape, and smaller choices give only smaller
results.

\subsection{Reading the colors as regular permissions}\label{sec:5.2}

A \(C_{n+1}\)-color supports its own label. A \(C_j\)-color \((a,E,h)\) supports a
\(j\)-request if its root grade is \(h\), its local higher request at the root is supported
by \(a\), and every \(j\)-child branch is permitted by \(E\). A branch is permitted by \(E\)
when its \(j\)-skeleton maps weakly into a template in \(E\) and at each skeleton vertex a
color at its image supports the local higher request there. Denote the branch language by
\(\mathcal L_j(E)\).

These languages have the finite format in Section~\ref{sec:2.3}. A state remembers a
template, a vertex in it and a chosen color there. On a \(j\)-edge it can choose a
descendant or stay, and on a higher edge it uses the chosen color's corresponding
permission. All indicated vertices and colors of all the templates are initial choices.
Decreasing a color only removes permissions.

For the product rule we need the inclusion
\[
                  \mathcal L_j(EF)
                  \subseteq\mathcal L_j(E)\odot\mathcal L_j(F).       \tag{7}\label{eq:7}
\]
We also need the analogous assertion for requests. A request supported
by a product color must split on the same shape and grades into two
requests supported by the respective factors.

We prove both assertions simultaneously by downward induction, the
case of a lone label being immediate. The skeleton of a branch in
\(\mathcal L_j(EF)\) may be much larger than its witnessing template.
It is the \emph{template} to which the exact-shape description applies.
Consequently the same weak map from the skeleton serves both factors.
At each occurrence the chosen color is dominated by a product of two
colors, so the higher splitting assertion applies to the local higher
request. Domination preserves the monoid label exactly. The choices
at different occurrences are independent, even when they have the
same image. For a request we split the local higher request at the
root by induction and each of its branches by the inclusion just proved.
In particular idempotent coordinates give \eqref{eq:3}, even for sets
containing labels with nontrivial period.

\subsection{Changing the grid}\label{sec:5.3}

We shall choose widths from the highest index down. When a lower
width changes, we must still be able to recover the information
already obtained in a smaller grid. The restriction maps below work
even when the grade caps are too small for saturation.

For grids \(g\le g'\) coordinatewise, the lift \(\iota\) acts
recursively on the components of colors and vertexwise on templates.
The lift of a downset is the large downward closure of its lifted
templates. The restriction of a large downset \(D\) is
\[
          \pi D=\{T\text{ in the small grid}:\ \iota T\in D\}.
\]
Thus restriction is always defined on downsets. On a large color it
acts componentwise whenever the outer grade vector fits the small grid.
By induction the lifts preserve and reflect the orders, and
\[
               \pi\iota=\mathrm{id},\qquad
               \iota c\le c'\ \Longleftrightarrow\ c\le\pi c'
                                                                    \tag{8}\label{eq:8}
\]
on matching slices. For downsets this is just the definition of the generated downset. For a
template, each chosen color is compared at the same grade vector, so vertexwise application
gives the assertion used at the next step. Lifts compose, since a lifted generator is itself
present and all other added elements are smaller.

Restrictions preserve products on downsets and on each allowed
fixed-vector monoid. Indeed, if a small template lifts into a large
product, its exact shape suffices to witness membership. At each
vertex the pairs needed to cover the lifted colors have vectors in
range. They therefore restrict, and \eqref{eq:8} puts the restricted
templates in the restricted downsets. By induction their products
dominate the required small colors. Conversely, lifting the small
factor templates suffices because the products of lifted colors dominate
the lifted products by \eqref{eq:8} and the higher restriction identity. More
explicitly, for a pair of smaller colors \(a,b\) of matching vector, the higher restriction
identity gives \(\pi((\iota a)(\iota b))=ab\), whence \(\iota(ab)\le(\iota a)(\iota b)\).
This proves the reverse inclusion. Units restrict to units since only equal vectors can be
compared. In particular a lift need not be postulated to preserve products.

Equivalently, a \emph{finite description} of a color gives its vector
and label and represents each downset by a finite family of generating
templates. Each vertex carries a finite set of colors described in
the same way. A description fits any grid
containing all its sizes and grades. In a larger grid evaluation is just the lift above. The
comparison of descriptions uses the weak maps and vertexwise domination recursively, with
each generator covered by some generator at the next comparison. This is independent of a
common fitting grid.

We shall also need to control the grades hidden inside a description.
This is possible by \emph{pruning}. If a color supports a request,
a smaller supporting color has a description using only grades
occurring at their respective indices in the request. Indeed, in a
witnessing template for each branch the image of the skeleton is
itself a rooted tree, with the nearest retained ancestor as parent,
since the image of the root is an ancestor of the entire image.
At each image vertex we need only the colors chosen for the occurrences
there, each pruned recursively to the local higher request it served.
A separate generator for each branch and the same pruning of the
root's higher color give the asserted description without increasing
widths. For a single branch this gives a smaller supporting template.
The restriction concerns the grades themselves, with no bound on the
number of occurrences of any given grade.

\section{Semantic stages in a grid}\label{sec:6}

The product law of Section~\ref{sec:5} splits permissions, but a
permission alone gives no word realizing the requests it supports.
For completeness we need
colors that hold at actual profinite words and split at any prescribed
cut of such a word. The following relations supply these colors.
The algorithm never evaluates the relations on profinite words.

\begin{lemma}\label{res:6.1}
In every finite grid there are closed truth relations for the colors, starting with the
graph of \(\mu\). At a fixed outer grade vector they are downward closed, multiplicative and
split at cuts. The profiles \(\Pi_j\) defined below are multiplicative. At each word the
full profile can be attached to any true higher color at the stage in \eqref{eq:10}. All the
relations commute with restriction to smaller grids on the retained grade vectors.
\end{lemma}

In this statement a relation on a slice lives in \(W\times B^{\mathrm{col}}_j\), with
decreases allowed in the finite coordinates. Its closed generation from a family means the
downward closure of the closure of all nonempty products of that family. We prove the lemma
in the next three subsections. The order of the induction matters. At index \(j\), splitting
at higher indices first gives the product law for \(\Pi_j\). This law then gives splitting
for the new colors.

\subsection{Construction from the top down}\label{sec:6.1}

Call a \(C_{n+1}\)-color true at \(u\) if it is \(\mu(u)\). Its graph is the closed
semigroup generated by the pairs for \(\varepsilon\) and the single letters. Write
\(F_{n+1,()}\) for just these generating pairs.

Inductively, for each higher grade vector \(\alpha=(h_n,\ldots,h_{j+1})\), the relation of
true \(C_{j+1}\)-colors on that slice is a compact downward-closed subsemigroup of \(W\times
B^{\mathrm{col}}_{j+1}\), generated with decreases by a compact family \(F_{j+1,\alpha}\).
Its splitting property, immediate at \(n+1\) from the morphism law, is as follows.

\emph{If a color is true at \(xy\), then there are true colors at \(x,y\) of the same vector
whose product dominates it.}

Define \(\Pi_j(u)\in D_j\) by all templates satisfied above \(u\). Satisfaction means
assigning to every vertex a \(\sim_j\)-class, weakly increasing along the edges, with the
root class above \(u\) for \(\le_j\). Each color at a vertex must be true at some
representative of the assigned class. These representatives can be different. The definition
gives a downset. Membership of a template is closed in \(u\), by using finitely many word
witnesses and projecting a compact set. Thus every upper condition \(E\subseteq\Pi_j(u)\) is
closed.

The product law we need is
\[
                       \Pi_j(xy)=\Pi_j(x)\Pi_j(y).                    \tag{9}\label{eq:9}
\]
For the inclusion from right to left, the witnessing class assignments
on a common shape multiply vertexwise. The products of classes are
well-defined and increasing by multiplicativity of \(\le_j\). For
each pair of colors of matching vector, the product of their chosen
representatives witnesses the product color by induction, hence also
every smaller color. A weak map pulls these witnesses back.

For the converse we adapt the repeated lifting of
cuts~\cite[Proposition 6.1]{Li}. The difficulty already arises at a
single vertex. Different colors there may require different
representatives. Lifting a cut once to each representative gives
successive comparisons of the factors, whereas a vertex in either
factor template needs a single class for all its colors.

Suppose the incoming factors have product below the assigned class,
as \(x,y\) do at the root. We visit a fixed list of representatives
of the indicated colors cyclically, lifting the current cut to the
next word by Section~\ref{sec:1.1}. At every visit the higher splitting
property gives two factor colors. Both sequences of word factors are
increasing for \(\le_j\), so the truth value of each positive test
on either side is eventually constant.

For each color separately, its infinitely many visits admit a
subsequence on which the factor colors are constant and the two
word factors converge jointly. Closedness makes the factor colors
true at the limiting words. Although these words may depend on the
color, eventual constancy gives a common class on each side above
the corresponding incoming factor. Each limiting pair has product
in the assigned class. Hence any such pair can serve as the incoming
cut for each child separately. Induction down the finite template
gives two templates of the same shape whose product dominates the
original, proving \eqref{eq:9}.

We can now apply Section~\ref{sec:4} with \(F=F_{j+1,\alpha}\),
\(B=B^{\mathrm{col}}_{j+1}\), \(D=D_j\), \(P=\Pi_j\), allowing
decreases also in \(B\). Denote the stages by \(R_{j,\alpha,t}\).
A color \((a,E,t)\) is true at \(u\) when \((u,a,E)\in R_{j,\alpha,t}\),
with the grades of \(a\) implicit in the slice. The family
\(F_{j,(\alpha,0)}\) consists of the triples
\[
                 (u,a,E),\qquad (u,a)\in F_{j+1,\alpha},
                              \quad E\subseteq\Pi_j(u).
\]
The family \(F_{j,(\alpha,t+1)}\) consists of the entire old stage
\(R_{j,\alpha,t}\) and its new generators \eqref{eq:5}, including
coordinate decreases. These families are compact. For
example, for fixed \(E,G\) the condition \(G\subseteq E\Pi_j(p)E\) is the finite union of
the closed requirements \(D\subseteq\Pi_j(p)\) over \(D\) with \(G\subseteq EDE\). Decreases
of the other finite components preserve compactness.

All true colors have the correct monoid label. Their projections to higher root components
are true, and the \(j\)-coordinate is contained in \(\Pi_j(u)\). Conversely \eqref{eq:6}
gives the following completion at a fixed word for \emph{every true higher color} \(a\)
there.
\[
       (a,\Pi_j(u),t)\text{ is true at }u
       \qquad\text{whenever } |D_j|\le t\le G_j .                   \tag{10}\label{eq:10}
\]
The definition of a stage does not use the cap on its own index, except to decide which
stages are retained. A grid will be called sufficient if \(G_j\ge |D_j|\) at every step.
Such caps can be chosen in descending order of the indices.

\subsection{Splitting at every fixed vector}\label{sec:6.2}

We prove the splitting property used in the induction. On a fixed
slice it suffices to split the generators, with factors anywhere in
the true relation on that slice. Indeed, for a product
\(xy=u_1(u_2\cdots u_s)\), comparability of cuts gives two possibilities.
If \(x\) cuts \(u_1\), a split of \(u_1\) followed on the right by the
remaining colors suffices. Otherwise \(x=u_1z\) with
\(zy=u_2\cdots u_s\), and the first color multiplies the left factor
given by induction on \(s\). The base case is a single generator.
Lifting of cuts, finiteness of the colors and closedness extend the
assertion to limits. Decreases preserve the same dominating split.

Consider the vector \((h_n,\ldots,h_j)\). Unrolling the definition of \(F\) gives the
following possibilities.

\begin{itemize}
\item If all grades vanish, its generators are atoms with successive coordinates below
\(\Pi_k\) there. Every cut of an atom splits off \(\varepsilon\), so
the full coordinates at the two atoms suffice by \eqref{eq:9}.
\item Otherwise let \(i\ge j\) be the smallest index with \(h_i>0\). At index \(i\) the
generators are the old true relation of grade \(h_i-1\) with the higher vector fixed, and
the idempotent enlargements at that stage, with decreases. Below \(i\) they carry arbitrary
coordinates below \(\Pi_{i-1},\ldots,\Pi_j\) at the very same word. All these lower grades
are zero.
\end{itemize}

An old generator splits at the preceding \(i\)-stage. The generator
rule at the new vector allows both factors to carry the full lower
coordinates, whose product gives the desired domination by \eqref{eq:9}.
Here we are using induction on \(h_i\) if \(i=j\), and the previously
established higher-level splitting if \(i>j\).

For a new generator at \(p^2=p\) it suffices to consider its full form
\(f\) before decreases. Let \(e\) be the old idempotent \(i\)-color
read on the new vector with the full lower coordinates attached.
This changes only the outer grade, leaving every grade tag inside
a template fixed. We have
\[
                            fe=ef=f,
\]
by \eqref{eq:5} and idempotence of the lower coordinates from \eqref{eq:9}. For \(p=xy\),
comparison with \(pp=xy\) gives \(px=x\) or \(yp=y\). Indeed in the first cut order
\(x=pz\), and in the second \(y=zp\). In a split of \(e\) as above,
we may thus multiply the left factor on the left by \(f\) in the
first case, or the right factor on the right by \(f\) in the second.
The words stay \(x,y\), and absorption makes the product dominate \(f\).
This proves splitting and closes the downward construction.

\subsection{Coherence}\label{sec:6.3}

For two nested grids, restriction of \(\Pi_j\) is the smaller \(\Pi_j\). On each common
grade vector the image under restriction of the true relation is \emph{exactly} the smaller
true relation at every word. The generating families likewise have the same images, allowing
decreases. In particular the truth of a finite description is independent of the fitting
grid used to read it.

The proof proceeds down the levels and, within a level, up the stages.
The assertion holds for the top label. For \(\Pi_j\), witnesses of a
lifted template restrict to witnesses in the small grid. Conversely
a true small color has a true lift at the same representative, since
any preimage dominates the lift by \eqref{eq:8} and truth is downward
closed. Thus the same classes witness the lifted template.

This observation and the assertion for the higher family give the
stage-zero case, including decreases since higher families already
allow them. Restriction is a continuous homomorphism on the fixed
finite coordinates, so compactness makes it commute with closed
generation. The projection of a downward-closed set is downward closed
by \eqref{eq:8}.

For the induction step an idempotent restricts to an idempotent.
In the other direction an old small idempotent triple at \(p\) has
an old large preimage there. Its idempotent power still has word \(p\)
and restricts to the specified triple. By the restriction identity for \(\Pi_j\) proved above and the
product-preserving property of restriction in Section~\ref{sec:5.3},
the enlargement in \eqref{eq:5} commutes with restriction; this gives
both directions for the new generators and hence for their closed
generated family.

Two incomparable grids have their coordinatewise maximum as a common
extension. None of these equalities requires sufficiency. This proves
Lemma~\ref{res:6.1}. \qed

\section{A grade bound independent of template sizes}\label{sec:7}

We need a bound of a different kind from \eqref{eq:10}. Fix a word \(u\), a level \(j\), and
numerical bounds \(\beta=(\beta_n,\ldots,\beta_{j+1})\) on all higher grades, including
those in nested descriptions. We allow \emph{all} template sizes. The bound below can depend
on \(u\) and \(\beta\). Its independence of the template sizes will let us choose these
sizes in descending order of the levels. The first wqo below controls
failure of a single finite description. The second controls failure
of an inclusion between entire profiles.

\subsection{Two well-quasi-order statements}\label{sec:7.1}

A quasiorder is a well-quasi-order (wqo) if every infinite sequence has an increasing pair
in sequence order. A sequence without such a pair is called bad.
We use the elementary consequences that every upward subset has a finite
generating set and that finite products of wqos are wqo. An upward
set without a finite basis would give a bad sequence by successively
choosing elements outside the upsets of their predecessors. For a
finite product one can pass to an infinite nondecreasing subsequence
in one coordinate at a time. Such a
subsequence exists by the infinite two-color theorem for pairs, coloring \(s<t\) according
to \(x_s\le x_t\) and excluding a bad infinite subsequence. The two-color theorem here
follows by repeatedly fixing one index and an infinite remaining set of one color from it,
then retaining infinitely many chosen indices of the same color.

For a quasiorder \(X\), let \(\mathcal D X\) be its downsets ordered by inclusion. We will
use that \emph{both} \(X\) and \(\mathcal D X\) are wqo for the raw bounded-grade
descriptions of Section~\ref{sec:5}. The second statement requires proof, since the first
alone does not imply it for arbitrary quasiorders.

Two operations occur in the descriptions. Write \(\mathcal F(X)\) for finite subsets with domination of
every element by some element of the other set, and \(\mathcal U(X)\) for finite nonempty
rooted trees with labels in \(X\), compared by weak maps with label increase. Both are wqo
when \(X\) is.

\begin{itemize}
\item In a bad sequence of finite sets, some element of the first set
would fail to be dominated by any member of infinitely many later
sets. This follows by finiteness, since each later set fails to
dominate the first. Repeating the argument on those later sets
would give a bad sequence in \(X\).
\item If there is a bad sequence of trees, we may choose each tree
of least size admitting a bad continuation of the prefix chosen so
far. The family of immediate child subtrees of these trees is wqo.
Otherwise it has a bad sequence with strictly increasing parent
indices, by finiteness at each parent. Appending this sequence to
the original prefix strictly before its first parent gives a bad
sequence, since comparison with a child implies comparison with its
parent. The first replacement contradicts minimality. But now the
root labels together with the finite sets of child subtrees have an
increasing pair. This pair gives a weak tree map, again a contradiction.
\end{itemize}

Suppose also that \(\mathcal D X\) is wqo, and likewise for \(Y\) when two inputs are used.

\begin{enumerate}
\item Every downset of \(X\times Y\) is a finite union of rectangles of
downsets, by distributing the intersections in the complement of the
upsets of a finite forbidden basis. Such unions are represented by
finite subsets of \(\mathcal D X\times\mathcal D Y\), so
\(\mathcal D(X\times Y)\) is wqo. The same conclusion for finite disjoint sums
follows componentwise.
\item A downset of \(\mathcal F(X)\) is a finite union of families \(\mathcal F(V)\) for
\(V\in\mathcal D X\). To avoid dominating a given finite forbidden set one must miss the
upset of some member of that set. Each choice of a missed member for
each forbidden set gives an intersection of allowed downsets, and the
union over the choices gives the assertion. This includes the empty
family and extends to nonempty finite subsets by restriction.
\item Every downset \(\mathcal A\) of \(\mathcal U(X)\) has a description by a finite family
of trees labeled in \(\mathcal D X\). An \(X\)-tree is accepted if it maps weakly into one
of them with each source label in its image downset.

Indeed, a finite forbidden basis has only finitely many rooted subtrees.
At a vertex \(z\) of a tree in \(\mathcal A\), let its state be the set
of these subtrees mapping into the subtree at \(z\). The occurring
states form a finite partial order under reverse inclusion. A state
allows the downward closure of all labels seen at its occurrences.
Each tree in \(\mathcal A\) thus maps increasingly into this order.

Conversely, a listed subtree mapping into the order with root at
state \(s\) belongs to \(s\). To prove this by induction, consider
an occurrence of \(s\) whose label dominates the root label. By induction
and reverse inclusion all child trees belong to \(s\), so their weak
maps can be attached independently at this occurrence. In particular
no forbidden tree maps to the order. Composition now proves exactness.
Unfolding the order into trees of strict chains starting at each
state gives the required finite description. Each chain carries the
label downset of its endpoint, and equal-state steps stay put.

Domination between such descriptions as elements of \(\mathcal F(\mathcal U(\mathcal D X))\)
implies inclusion of the described languages, by composition. This proves the wqo assertion
for \(\mathcal D\mathcal U(X)\).
\end{enumerate}

The constructions begin with finite labels and finite grade sets. A raw template is a tree
over nonempty finite sets of higher descriptions. A raw color uses a higher description, a
finite set of such templates and a grade. The comparison is precisely that of
Section~\ref{sec:5.3}. The preceding closure argument therefore proves both wqo statements
by induction. We have used no size bounds on the trees.

The first wqo statement gives \emph{bounded-grade persistence}. For
any \(u\), level and finite bounds on \emph{all} grades in a description,
there is a neighborhood of \(u\) on which every true color so described
is true also at \(u\), simultaneously over all fitting grids. Indeed,
the descriptions false at \(u\) form an upward set by coherence and
weakening. Each of its finitely many generators remains false in a
neighborhood by closedness of its truth condition. Their common
neighborhood works for every description. We say that a request is
supported at a word if some color true there supports it in the grid
under consideration. Pruning extends persistence to support of requests
with all grades so bounded.

\subsection{A finite observation of an infinite monoid}\label{sec:7.2}

A fixed finite width cannot in general detect an entire downset.
For example, at the highest index let \(s_m\) be the downset generated
by a chain of \(m\) singleton markings alternating between two different
labels, always starting with the first. These downsets increase strictly,
since adjacent different markings require a strict step in a weak map
to such a chain. On every finite grid the membership tests stabilize
to those of \(s=\bigcup_m s_m\). Thus \(s_m\to s\) in the topology of
coordinatewise convergence, yet no \(s_m\) contains \(s\). The principal
upset of \(s\) is closed and fails to be open.

We need a finite test for inclusion that respects multiplication even
when no fixed width suffices. For this we first keep all widths.
Let \(X\) denote the raw \(j\)-templates with grades bounded by \(\beta\), and set
\[
                            D^\infty=\mathcal D X.
\]
This is the inverse limit of the finite \(D_j\) with higher grade caps
exactly \(\beta\) as all widths vary. Indeed, a downset determines each
finite coordinate by membership of the descriptions fitting that grid.
Conversely a compatible tuple determines membership of any description
by its value in any fitting grid. Coherence of the restrictions
\eqref{eq:8} makes the choice immaterial and the family downward closed.
The order is inclusion and the product is coordinatewise by
Section~\ref{sec:5.3}. As a closed subspace of a countable product
of finite monoids, \(D^\infty\) is compact with continuous multiplication.
Write \(\pi_g\) for restriction to a finite coordinate.

The values \(\Pi_j^g(x)\) define a multiplicative \(P^\infty(x)\in D^\infty\) by
Section~\ref{sec:6}. For every \(s\in D^\infty\), the condition \(s\subseteq P^\infty(x)\)
is closed, being an intersection of the finite-coordinate conditions.

The second wqo statement now lets us replace finite-width observation
by a finite quotient tailored to the upset
\[
                          U=\uparrow P^\infty(u).
\]
The new preorder compares membership in \(U\) in \emph{all two-sided contexts}.
Thus \(a\) is below \(b\) if \(xay\in U\) implies \(xby\in U\) for every
\(x,y\). This coarsens inclusion and is compatible with multiplication. It has finite index.
In fact the set of triples with \(xay\in U\) is upward closed in \((D^\infty)^3\), hence
generated by finitely many triples. Membership in all contexts is determined by the set of these
triples whose middle coordinate is below \(a\).

Let \(\phi:D^\infty\to Q\) be the quotient by mutual implication with this order. It is a
monotone homomorphism to a finite ordered monoid. Taking the identity context gives
\[
         \phi(s)\ge\phi(P^\infty(u))\quad\Longrightarrow\quad
                                 s\supseteq P^\infty(u).            \tag{11}\label{eq:11}
\]
For \(q\in Q\), the set \(\{s:\phi(s)\ge q\}\) is closed. It is an upward subset of a wqo,
so a finite union of principal upsets, each closed by the finite-coordinate description. Its
inverse image under \(P^\infty\) is closed by the same argument. \emph{Only these closed
upper conditions are asserted.} The alternating chains above explain
why one cannot infer continuity from these conditions.

\subsection{Lifting the finite enlargement}\label{sec:7.3}

\begin{lemma}\label{res:7.1}
For the fixed \(u,j,\beta\) there is \(H(u,j,\beta)\) with the following property in every
sufficient grid. Suppose the local higher request at a root is supported at \(u\), and every
\(j\)-branch there belongs to \(\mathcal L_j(\Pi_j(u))\). If all grades of indices \(>j\) in
the whole request are bounded by \(\beta\), the combined request is supported at \(u\) with
grade
\[
                        h_j=\min(G_j,H(u,j,\beta)).
\]
It is also supported with any larger allowed grade there.
\end{lemma}

The quotient \(Q\) depends on \(u,j,\beta\) alone. It must serve all
higher vectors, widths and first monoids. We first consider grids
whose higher caps equal \(\beta\), without assuming sufficiency. For
a fixed higher vector \(\alpha\) we compare two constructions with
the same \(B=B^{\mathrm{col}}_{j+1}\) and \(F=F_{j+1,\alpha}\).
In the actual stages at \(j\) the last monoid is \(D_j\). In the
auxiliary stages of Section~\ref{sec:4} it is \(Q\), with map
\(\phi P^\infty\). We claim that for every auxiliary triple
\((x,a,q)\) at stage \(t\) there exists \(s\in D^\infty\) with
\[
                 q\le\phi(s),\qquad
                 (x,a,\pi_g s)\in R_{j,\alpha,t}^{g}.              \tag{12}\label{eq:12}
\]
Here the actual stages are defined as far as needed, independently
of the retained cap at \(j\). In \eqref{eq:12} the grid \(g\) is
fixed. The witness \(s\) may depend on \(g\), whereas \(Q\) and the
stage budget do not.

At the initial generators \(s=P^\infty(x)\) suffices. The condition
\eqref{eq:12} is closed by compact projection and the closed upper
conditions on \(\phi\). It is stable under multiplication and decreases
in \(a,q\). For an idempotent auxiliary triple at \(p\), the idempotent
power of a witness \(s\) in the inverse limit still satisfies
\eqref{eq:12}, since the finite coordinates converge along factorial
powers, the auxiliary triple is idempotent and the upper condition is
closed. In detail,
\(q=q^{k!}\le\phi(s^{k!})\) for every \(k\ge1\), and
\((p,a,(\pi_gs)^{k!})\) stays in the same actual stage. At the limit this
gives the required inequality even if \(\phi\) is discontinuous. Now \(s P^\infty(p)s\), using this
powered \(s\), witnesses the auxiliary enlargement. Its finite projection is the actual
enlargement of an idempotent triple. This proves \eqref{eq:12} by induction.

By the sharpened form of \eqref{eq:6} at \(t=\delta(Q)\), for \emph{every} true higher \(a\) at \(u\), the
auxiliary triple with last coordinate \(\phi(P^\infty(u))\) is present. From \eqref{eq:11}
and \eqref{eq:12}, the actual stage therefore contains \((u,a,\Pi_j^g(u))\) by weakening.
This bound is independent of \(B,F\), the vector \(\alpha\), and all widths. This is where
the ideal of \(D\) alone in Section~\ref{sec:4} is used.

In a general sufficient grid with \(G_j<\delta(Q)\), \eqref{eq:10}
already gives the claim. Otherwise pruning the root's higher color
and the individual templates witnessing its branches gives descriptions
within the stated bounds. At the same widths with higher caps \(\beta\),
these descriptions are still true, respectively satisfied, by coherence.
The preceding argument in that grid gives the full profile, which
we may weaken to the downset generated by the pruned templates.
The resulting description fits the original grid, so coherence transfers
it back. This proves the lemma with \(H(u,j,\beta)=\delta(Q)\).
Retention of the previous stage gives monotonicity in \(h_j\). \qed

The coarser \(H=\lambda(Q)\) suffices as well. In both cases the
word and higher grade bounds are fixed before the widths vary.
There is no assertion of uniformity over words.

\section{Compact representatives and transfer of grades}\label{sec:8}

Lemma~\ref{res:7.1} bounds the grade at a fixed word once the higher
grades are bounded. In a sequence of grids the supporting word may
vary, and some grades inside the branches may grow without bound.
We first reduce the choice of supporting classes to finitely many
possibilities and then show how to transport the grades.

\subsection{A compact ordered-space lemma}\label{sec:8.1}

\begin{lemma}\label{res:8.1}
Let \(X\) be a compact metrizable space with closed partial order. Given any family
\((O_x)_{x\in X}\) of neighborhoods of their respective points, for each \(p\in X\) there
exist a finite set \(F\subseteq \uparrow p\) and a neighborhood \(V\) of \(p\) such that the
following holds.

Take any finite tree labeled increasingly by points \(x_z\in X\) with its root in \(V\).
There is an increasing relabeling by \(y_z\in F\) with \(x_z\in O_{y_z}\) at every vertex.
The same conclusion applies to a forest above a point of \(V\), by adjoining that point as
an extra root.
\end{lemma}

\begin{proof}
It suffices to work with open \(O_x\), since replacing each neighborhood
by its interior only strengthens the conclusion. Call a point good if
the conclusion holds there. We shall show that a maximal bad point
would itself be good, by considering the first exit from its neighborhood
along each path.

First suppose bad points exist. Starting at any one of them, we form
an increasing sequence of bad points using a countable open base of
\(X\), enumerated with repetitions if necessary. At the step for a
basic open set, the next point is a bad point in that set weakly above
the current point if one exists, and otherwise the current point.
Compactness gives a subsequential limit \(p\), above the entire sequence
by closedness of the order. If \(p\) were good, its witnessing open
neighborhood would contain a member of the sequence. The same neighborhood
and finite set would work for that member, since all representatives
above \(p\) are above it as well. Thus \(p\) is bad. A bad \(q>p\)
would belong to a basic open set disjoint from the closed set
\(\downarrow p\). At the step for this set, \(q\) would have been
available, forcing the sequence outside \(\downarrow p\). Hence
\(p\) is maximal among the bad points.

Each \(q>p\) now has a witnessing open neighborhood and a finite set
above \(q\). Together with \(O_p\), finitely many of these neighborhoods
cover \(\uparrow p\). Let \(U\) be their union, including \(O_p\).
The points \(x\) with \(\uparrow x\not\subseteq U\) form a closed set,
the projection of the compact set of pairs \(x\le y\) with \(y\notin U\).
Thus some neighborhood \(V\subseteq O_p\) of \(p\) satisfies
\(\uparrow x\subseteq U\) for every \(x\in V\).

In a tree rooted in \(V\), all vertices before the first exit from
\(O_p\) on their path receive the label \(p\). At each first exit one
of the selected good neighborhoods contains the exit point and supplies
a relabeling of its entire subtree. All the new labels are above \(p\),
so the relabelings fit together. The union of their finitely many
available sets with \(\{p\}\) witnesses goodness of \(p\), a contradiction.
\end{proof}

The conclusion is local at \(p\). The representatives above \(p\) need not work above every
other point of \(V\). The lemma gives exactly the direction of replacement used below.

\subsubsection*{Comparison classes}

For \(X=W/{\sim_j}\) we need neighborhoods of classes, whereas
transfer is initially available near individual words. Suppose that
at each word \(x\) certain occurrences can be transported to \(x\)
from an open neighborhood of \(x\), with a bound possibly depending
on \(x\). Each class \(c\) is compact, so finitely many such
neighborhoods centered in \(c\) cover it. If \(U\) is their union
and \(\rho:W\to X\) the quotient map, then
\(O_c=X\setminus\rho(W\setminus U)\) is open because \(\rho\) is closed, contains \(c\),
and satisfies \(\rho^{-1}(O_c)\subseteq U\). Thus every representative of every class in
\(O_c\) is covered. A vertex labeled by a class in \(O_c\) can therefore transport any
number of its occurrences, using possibly different representatives in \(c\), with the
maximum of the finitely many bounds.

For instance, for true colors from a fixed finite set, closedness
gives neighborhoods on which no new colors occur. The lemma then
replaces whole trees of classes near \([p]\) by a finite ordered set
above \([p]\) preserving every indicated color. All
classes in an actual template can be transported simultaneously, and all representatives
needed at one vertex end in the \emph{same} class.

\subsection{The transfer assertion}\label{sec:8.2}

The preceding argument works for a fixed finite set of colors.
When the grid varies, we must also control the grades of the local
requests served by those colors. We shall preserve bounded grades
above a cutoff and allow safe changes at or below it. Throughout this
section grids are sufficient. In the following assertion for
\(1\le j\le n+1\), the word, comparison indices, \(M\) and \(n\)
are fixed as the grid varies.

\begin{lemma}\label{res:8.2}
Fix a word \(u\), an index \(r\) with \(j-1\le r\le n\), and finite bounds on grades of
indices \(k>r\). There exist a neighborhood \(V\) of \(u\) and a finite \(B\), independent
of the grid, with this property. If a \(j\)-request \(R\) is supported at \(v\in V\) and
respects those bounds everywhere, there is a request \(R'\preceq_j R\) supported at \(u\) in
the same grid. It keeps every grade of index \(>r\) unchanged and all its grades are at most
\(B\).
\end{lemma}

For \(r=j-1\) this is bounded-grade persistence from Section~\ref{sec:7}, and at \(j=n+1\)
it is just continuity of the label.

The induction requires us to transport a \(j\)-branch before giving
its root a grade at index \(j\). The following \emph{branch transfer} property at
index \(j\) follows from the assertion for \(j+1\) and will also be
used directly. For \(j\le r\le n\) with grades above \(r\) bounded as
above, there is a neighborhood of \(u\) and a finite bound such that any
\(j\)-branch in \(\mathcal L_j(\Pi_j(v))\) for \(v\) in this neighborhood, respecting the
bounds, can be transferred into \(\mathcal L_j(\Pi_j(u))\). All grades above \(r\) stay
unchanged and all output grades are bounded uniformly over grids and branches.

Indeed, Lemma~\ref{res:8.2} at \(j+1\) supplies the neighborhoods
and bounds for the preceding argument on classes. Lemma~\ref{res:8.1}
at \([u]\) then gives finitely many target classes, so the maximum
of their bounds suffices. A template witnessing permission of the
branch has classes assigned above \(v\). With \([v]\) adjoined as
a temporary root, the lemma relabels this tree increasingly in the
finite set above \([u]\).

At each occurrence in the expansion the chosen color supports a local
higher request at a representative of the original class. Induction
transports this request to a representative of the new class. The
resulting true colors for all occurrences at a template vertex can
therefore mark that vertex together. As in pruning, the induced
ancestor tree on the image of the branch skeleton dispenses with unused
vertices. The resulting template is satisfied above \(u\) and has no
more vertices than the original. This proves transfer at the \emph{same}
width \(K_j\). The colors at a vertex may differ. What matters is that
their representatives have reached the same class.

\subsection{Proof of Lemma 8.2}\label{sec:8.3}

We argue by downward induction on \(j\), using branch transfer from
the assertion at \(j+1\). To reset the root grade under the second
clause of \(\preceq_j\), we must decrease the vector \eqref{eq:2}
lexicographically. We therefore look first for the highest index at
which the maximum is excessive. The thresholds for this comparison
can all be chosen before the request or grid is known.

We begin with \(k=r\) and the given bounds above \(k\), the case
\(r=j-1\) having been settled. Whenever \(k>j\), Lemma~\ref{res:8.2}
at \(j+1\) with cutoff \(k\) applies to the local higher request at
the root, and branch transfer with the same cutoff applies to all
\(j\)-child branches. Indeed, a true \(C_j\)-color has true higher
projection and its \(j\)-coordinate is contained in \(\Pi_j(v)\).
On the intersection of the two neighborhoods a
common bound \(b\) controls \emph{all} output grades.

If the maximum input grade at index \(k\) anywhere in the request
exceeds \(b\), these transfers strictly lower that maximum and preserve
every grade above \(k\). Each local higher request changes by
\(\preceq_{j+1}\), and the vector of maxima strictly decreases. At \(u\) the
new local higher request at the root has support and all new
\(j\)-branches are permitted by \(\Pi_j(u)\). With higher grades
bounded by \(b\), Lemma~\ref{res:7.1} combines them at one root with
a bounded grade. The strict decrease just proved allows this choice
by the second clause of \(\preceq_j\).

If the maximum is at most \(b\), no transfer is made at this step.
We now have the additional bound \(b\) at \(k\) and can continue at
\(k-1\). All subsequent transfers must preserve the grades at the
index just passed. This is the only case requiring another step.

If we reach \(k=j\), all higher grades have bounds, say \(\beta\).
The root and branch transfers with cutoff \(j\) preserve these grades.
Let \(H=H(u,j,\beta)\) be given by Lemma~\ref{res:7.1}. For \(h_j>H\)
the input grade fits the grid, so \(H<G_j\) and we can combine the
transferred data at grade \(H\) by the first clause of \(\preceq_j\).
For \(h_j\le H\) bounded-grade persistence gives support at \(u\)
without changing the request.

There are only finitely many alternatives. The intersection of their
neighborhoods and the maximum of their output bounds work for all
requests and grids, completing the induction. \qed

The extra vector \eqref{eq:2} allows the joint root grade to be reset even when a large
inner grade occurs only off the path determining the first coordinate of \eqref{eq:4}.

Taking \(r=n\) in branch transfer requires no initial grade bounds. We use this case for the inherited lower branches.

\section{Existence of a finite certificate}\label{sec:9}

We can now choose the parameters of a single list. Ideal descent in
the enlargement lemma bounds the number of successive correction
stages. The contextual quotient makes this bound independent of the
widths at a fixed word. The transfer argument of Section~\ref{sec:8}
lets us use that bound when the word and grades vary with the grid. We shall see that
these three facts suffice to choose the next width before any of the
lower grade caps are known.

For a sufficient grid let \(\mathcal T_*\) consist of all \(C_1\)-colors
true at some word, read as rows by Section~\ref{sec:5.2}. This finite
set will first serve as the source of support for cyclic tests. Once
the widths are chosen we shall derive its rows in the required order.

\subsection{The semantic insertion to be checked}\label{sec:9.1}

The remaining difficulty is to support the join required by an
idempotent enlargement. The new root must accommodate the old root
together with every predecessor branch retained there.
Fix \(i\) and an idempotent word \(p\) with an idempotent true \(C_i\)-color
\[
                     a_i=(a,E,h_i),\qquad h_i<G_i.
\]
By \eqref{eq:10}, adjoining the full coordinates \(\Pi_j(p)\) and
grades \(G_j\) for \(j=i-1,\ldots,1\) gives a true old row \(r\).
Its coordinates are idempotent by \eqref{eq:9}, so \eqref{eq:3}
follows from \eqref{eq:7}. The middle language is
\[
                            Z=\mathcal L_i(\Pi_i(p)).
\]
These are the data for the insertion producing \(E\Pi_i(p)E\) with grade \(h_i+1\). The
grades below \(i\) will be reset to zero.

For \(D\in Z\), consider a witnessing template with its class assignment
and expansion. At the image of the branch root, the chosen
\(C_{i+1}\)-color \(c\) is true at some representative \(v\).
Then \(p\le_i v\), so \(v\sim_{i-1}p\). The subtree of the template
at this image is satisfied above \(v\) and witnesses all the
\(i\)-children of \(D\) at once. The color
\[
                            (c,\Pi_i(v),G_i)                         \tag{13}\label{eq:13}
\]
is true at \(v\) by \eqref{eq:10}. For \(i=1\) this proves the side test, including
agreement on the base. No width choice is needed for that test.

\subsection{Choosing the next width}\label{sec:9.2}

One might try to support the join in the original predecessor class.
The examples in Appendix~\ref{sec:C} require exactly one extra template
vertex at that prescribed class for arbitrarily large widths, which
is why we allow the supporting class to change.

\begin{lemma}\label{res:9.1}
Let \(i>1\). Fix all widths and sufficient caps at indices \(\ge i\). There is a finite
bound such that for every \(K_{i-1}\) at least that large, and \emph{all} remaining choices
completing a sufficient grid, every insertion of Section~\ref{sec:9.1} at \(i\) passes the
side test against \(\mathcal T_*\).
\end{lemma}

The threshold is chosen before any of the lower caps, including \(G_{i-1}\). In symbols,
after fixing the upper data the order is
\[
 \begin{gathered}
 \exists K_*\quad\forall K_{i-1}\ge K_*\quad
 \forall\text{ sufficient completions}\\
 \forall\text{ applicable insertions and input pairs}\quad
 \exists\text{ a supported join}.
 \end{gathered}
\]
If no such threshold existed, we would have failing pairs \(D_t,R_t\)
with \(K_{i-1}\to\infty\), each \(R_t\) supported by its old row.
Let \(p_t,v_t\) be as in Section~\ref{sec:9.1}. The data at indices
\(i,\ldots,n\) range over fixed finite sets. Along a subsequence we
may therefore assume that \(a_i,c\), the witnessing template of \(D_t\)
and the image of its root are fixed. The expansions need not have
bounded size.

For each color at each template vertex one representative suffices,
with \(v_t\) for the distinguished occurrence. There are only finitely many representative positions to track, so
along a further subsequence all these representatives and \(p_t,v_t\)
converge jointly. Write \(p,v\) for
the last two limits. By closedness \(a_i\) is true at \(p\), \(c\)
is true at \(v\), and
\[
                            v\sim_{i-1}p .
\]
The limiting representatives still witness the class assignment and
all its comparisons. In particular the fixed subtree for the
\(i\)-children is satisfied above \(v\). Thus \eqref{eq:13} at \(v\)
serves the higher data of the new root for \emph{every} \(D_t\) on
this subsequence, however large the expansion.

It remains to accommodate the retained \((i-1)\)-branches. Since
\(C_i\) is fixed and finite, the neighborhoods in Section~\ref{sec:8.1}
preserve all true \(C_i\)-colors in a class. Lemma~\ref{res:8.1} on
\(W/{\sim_{i-1}}\) at \([p]\) gives a finite ordered set \(F\) of
classes above \([p]\). For all sufficiently large \(t\), adjoining
\([p_t]\) as a temporary root lets us relabel any forest of templates
satisfied above \(p_t\) increasingly in \(F\), retaining all indicated
colors. Classes with no permitted colors play no role in the relabeled
forest and may be omitted.

One template now suffices for the old root and all its retained
\((i-1)\)-children.
Its root at \([p]\) carries \(\{a_i\}\). Below this root are the
unfoldings of \(F\) into strict chains starting at any of its states.
A chain carries all colors true at some representative of its last
class. The resulting template is satisfied above \(v\) and has fixed
finite size, so it fits \(K_{i-1}\) for all sufficiently large \(t\).
Indeed, \(a_i\) supports the unchanged \(i\)-request of the old root.
Each \((i-1)\)-child expansion maps into an unfolding by recording
successive strict increases and staying at the same vertex for an
equality. Arbitrarily many children may share an unfolding. Thus the
entire retained branch, including the extra vertex for the old root,
fits the same bound.

For each \(j<i-1\), the old \(j\)-branches are permitted by
\(\Pi_j(p_t)\). Branch transfer at \(p\) with cutoff \(n\) applies
for all sufficiently large \(t\), simultaneously at the finitely many
such indices. It takes all these branches into
\(\mathcal L_j(\Pi_j(p))\) in their \emph{own} grid. Since
\(p\sim_{i-1}v\), we have \(\Pi_j(p)=\Pi_j(v)\) at these indices,
so the transferred branches can hang from the new root.

At \(v\), successive applications of \eqref{eq:10} extend \eqref{eq:13}
by the full coordinates \(\Pi_j(v)\) with grades \(G_j\) for \(j<i\).
The resulting true row supports the join, contrary to failure.
This proves Lemma~\ref{res:9.1}. \qed

We may begin with any \(K_n\ge1\) and \(G_n\ge |D_n|\). For the
main theorem \(K_n=1\) suffices. At \(i=n,n-1,\ldots,2\),
Lemma~\ref{res:9.1} gives \(K_{i-1}\), after which we can choose
\(G_{i-1}\ge |D_{i-1}|\). The lemma quantifies over \emph{all}
sufficient completions, so none of these choices invalidates an
earlier one. Appendix~\ref{sec:B} gives a direct construction of
the width threshold from a finite cover of the space of classes.

\subsection{Ordering the rows}\label{sec:9.3}

Truth at a word gives a row of \(\mathcal T_*\), but we still owe
that row a derivation from earlier ordinary premises. For the moment
we allow \(\mathcal T_*\) only as a source of support for the cyclic
side tests. Let \(\mathcal T\) be the least subset of the finite
universe of \(C_1\)-rows closed under the ordinary rules of
Section~\ref{sec:2} with these side tests. In insertions we may
restrict \(Z\) to languages given by grid downsets. We claim that
\(\mathcal T_*\subseteq\mathcal T\).

We induct on the grade vector in lexicographic order, with \(h_n\)
most significant. For each slice it suffices to derive the rows
of the generating family \(F\) in Section~\ref{sec:6}. Indeed,
\eqref{eq:7} handles products and weakening handles decreases.
Limits contribute no further rows, since the finite row coordinate
of a convergent sequence is eventually constant.

At the zero vector the generators are atoms. Any expansion supported by a true color at a
word has a realization there, with that word as root. This follows recursively by picking
the true representatives at the classes of the witnessing templates and using the increasing
class orders. Thus all branches at singleton-successor indices are constantly labeled by the
atom label. For the ST exception, every permitted \(1\)-branch has the required alphabet
condition and can be given a root grade supported by \(\mathcal T_*\) by the argument for
\eqref{eq:13} at level 1, which uses only \(p\le_1 v\) and does not require idempotence of
\(p\). This proves the atom test.

Otherwise let \(i\) be the smallest index with positive grade.
By Section~\ref{sec:6.2}, the generators at \(i\) come from the
old true relation at grade one less, either directly or by idempotent
enlargement. In both cases \eqref{eq:10} extends the old color at the
same word by the full lower coordinates with grades \(G_j\) for \(j<i\).
Even with these lower grades at their caps the vector is
lexicographically earlier. Thus the extended row belongs to
\(\mathcal T\) by induction.

In the first case promotion and weakening suffice. In the second
case the insertion of Section~\ref{sec:9.1} at the idempotent \(p\)
passes its side test by Section~\ref{sec:9.2} or the bottom case.
Formula \eqref{eq:7} gives the required inclusion for \(E\Pi_i(p)E\).
The insertion retains the lower coordinates with their grades reset
to zero. Weakening now gives every required generator.

Ordering \(\mathcal T\) by stages of first derivation puts all ordinary
premises before their conclusions. Since \(\mathcal T\) contains
\(\mathcal T_*\), every cyclic test still holds when the entire list
is available. Here we need only monotonicity in the set of possible
output rows.

\subsection{The two searches}\label{sec:9.4}

We now have the semidecision left open in Section~\ref{sec:1.2}.
If \(S\) is pointlike and \(u\) lies in its common class, the
one-vertex template marked by \(S\)
belongs to \(\Pi_n(u)\). Starting from the true color \(\mu(u)\),
successive applications of \eqref{eq:10} down to index 1 at \(u\)
give a true row permitting every path over \(S\). Thus the list
just constructed passes the query.

Finite lists, grammars and justifications can be enumerated by total
encoding length and checked by Section~\ref{sec:2}. By
Proposition~\ref{res:3.1} and the preceding paragraph this search
succeeds exactly on pointlike sets. The finite-test search of
Section~\ref{sec:1} succeeds exactly on their complement. For \(n>0\)
a fair interleaving of the two searches therefore terminates, since
every individual check is finite. This gives a decision procedure
uniform in \(n\), the alphabet and the morphism.

The reductions of Section~\ref{sec:1} now give covering and membership at every positive
integer level for both bases. At \(n=0\) the direct base test of
Section~\ref{sec:1.2} suffices. This proves the main theorem. The computable witness bound of
Section~\ref{sec:10.4} follows from termination. No elementary or primitive-recursive
running-time estimate follows from this argument. \qed

\subsection{Changing the finite basis}\label{sec:finitebases}

The construction gives uniform finite-list covering at every integer
level over \emph{any finite quotient-closed Boolean algebra of regular
languages supplied as input}. One may give the basis by a morphism
\(\eta:A^*\twoheadrightarrow N\) to a finite monoid, taking all unions
of its fibers. Indeed, agreement on a finite algebra given by automata
is a finite-index congruence by quotient closure. Its classes are the
nonempty Boolean cells, computable together with representatives, so
concatenating representatives gives the table for \(N\). At zero a
direct test of the cells suffices. At positive levels only the atom rule and the bottom insertion in the
positive certificate rules need to reflect the choice of basis.

Let \(J=\eta^{-1}(1_N)\). The exact sets of successors of the atoms
at index one are
\[
   \{y:\varepsilon\le_1 y\}=J,\qquad
   \{y:a\le_1 y\}=J a J\quad(a\in A),
\]
where regular languages again denote their clopen extensions. The
right sides are positive tests true at the respective atoms.
Conversely a marked product containing \(\varepsilon\) has no marker.
One containing \(a\) has either no marker, in which case its gap
contains the entire fiber of \(a\), or the one marker \(a\) with
both gaps containing \(J\). This proves the equalities. The same
factorization at a letter is used in~\cite[Section~5]{Li}.

Refining \(\mu\) by \(\eta\) and finite recognizers of the languages
\(J a J\) makes these conditions visible on labels. At index one the
atom rule requires the root label of each permitted branch to lie
in the indicated successor set and the branch to have support after
a root grade is supplied, as in the original Straubing--Th\'erien
rule. For \(i\ge2\) the singleton rule still
applies because \(B_1\) contains \(\{\varepsilon\}\) by the one-letter
occurrence tests. In bottom insertion, agreement means equality of
\(\eta\)-values. These are finite checks. Atoms are sound by the
displayed equalities and deletion of the parent in the descent of
Section~\ref{sec:3.1}. Bottom insertion uses \eqref{eq:1}, whose proof
uses only agreement on the basis at this step.

For completeness the comparison, cutting and product laws of
Section~\ref{sec:1.1} hold by quotient closure and the Boolean operations.
Sections~\ref{sec:4}--\ref{sec:8} use only these laws, compactness and
finite labels. In Section~\ref{sec:9.3} each branch above an atom has
its root in the displayed successor set and obtains support by
\eqref{eq:13}. At bottom insertion \(p\le_1 v\) ensures
\(\eta(p)=\eta(v)\). Higher joins are unchanged. Thus the positive
search remains complete. Enumerating separating tests from the given
finite basis supplies the other search. No bound on the size of the
basis is fixed in advance.

\par\smallskip\noindent\textbf{Positive levels.}
The same lists also recover the finite-basis half-level covering result
of~\cite{Li}. For \(P_n\), \(n\ge1\), failure is equivalent to
\[
   \exists x\in K\quad\forall i\in\{1,\ldots,d\}\quad
   \exists y_i\in L_i\quad x\le_n y_i .
\]
In our initial example, \(x=a\), \(y_1=a\) and \(y_2=ab\) witness
failure for \(P_1\) over ST. The test ``contains \(b\)'' distinguishes
the two leaves but does not prevent either comparison from the root.
In general such a tuple defeats every positive cover. Otherwise for
each \(x\in K\) some \(L_i\) contains no successor of \(x\).
Compactness of \(L_i\) gives a finite intersection of positive tests
containing \(x\) and missing \(L_i\), and compactness of \(K\) gives
a finite cover.

The corresponding query is a single star, with root label in the
region for \(K\) and one leaf of index \(n\) in the region for each
\(L_i\), with arbitrary root grades. Soundness gives the tuple.
Conversely each \(y_i\) supplies its own one-vertex template in
\(\Pi_n(x)\). Attaching full profiles at \(x\) down to index one
gives a row serving all leaves together. Enumerating finite covers
settles the opposite case. This use of a star illustrates exactly
where the Boolean problem needs paths of unbounded length.

\subsection{One finite model for trees with mixed indices}\label{sec:alltrees}

The decision procedure settles each agreement question separately.
Can we replace the ordered space of classes by a single finite
structure that answers all tree queries, even when the tree is
arbitrarily large and successive edges ask about different levels?

Fix \(n\ge1\), a finite basis as in Section~\ref{sec:finitebases}
and a finite labeling morphism \(\mu\). The input labels need not
determine the letter sets. A query is a finite rooted
tree with a label in \(M\) at each vertex. Each edge from parent to
child asks for \(x\le_i y\) or \(x\sim_i y\), with its own
\(1\le i\le n\). We seek one word in \(W\) per vertex with the given
label, serving \emph{all} incident edges. The root word is free.
One may also specify a finite collection of regular constraints
in advance by including their recognizers in the morphism.

\begin{treethm}
From the basis, \(\mu\) and \(n\) one can compute finite families
\(\mathcal F_i\subseteq P_i\), \(1\le i\le n\), that suffice
simultaneously for every query. Use as points all tuples consisting
of a label and the truth vectors on these families realized together
by a finite word. Interpret \(\le_i\) by inclusion of the \(i\)-th
vectors and \(\sim_i\) by equality of those vectors. A query has a
solution in this finite structure if and only if it has a solution
in \(W\). For the canonical families below one can compute the
least common marker bound that suffices.
\end{treethm}

In particular, the tests are computed \emph{before} the tree is given.
The result of~\cite[Theorem~3.1]{Li} decides a given tree of positive
comparisons. To change the order of these quantifiers we will need a
single list certifying all realizable trees. The representative classes
used to obtain that list must be chosen starting at the \emph{lowest}
index. The widths will then be chosen in the opposite order.

\par\smallskip\noindent\textbf{Normal form.}
For a nonnegative marker bound \(r\), the initial partition consists
of the basis cells. At \(i>0\) our tests are all marked products with
at most \(r\) markers whose gaps are cells of the preceding partition
at the same bound. Their truth vectors define the next partition. Write \(V_r\)
for the resulting finite structure. Regular operations compute its
occurring tuples, which by clopenness and density are also the tuples
occurring in \(W\). Increasing \(r\) refines the partitions. Each old
gap is a union of new cells, so each old test is a union of new tests.
Inductively, every fixed positive test at \(i\) is a union of tests at
that index for all sufficiently large \(r\).

In \(V_r\) a comparison at \(i\) forces equality of every lower vector,
by the zero-marker tests. This also holds in \(W\). Thus for successive
edges of indices \(i>j\), the \(j\)-edge and its subtree can hang from
the first vertex instead of the middle one without changing any solution,
for either type of edge. Since the sum of depths falls, we may assume
nondecreasing indices on every path. For edges asking only for
\(\le_i\), the normalized queries are precisely the \(1\)-requests
of Section~\ref{sec:2.1} with grades erased. We first construct the
list over the refinement of \(\mu\) in Section~\ref{sec:finitebases}.

\par\smallskip\noindent\textbf{A finite obstruction set.}
Let \(X_j=W/{\sim_j}\), including \(X_0\), and call an ungraded
\(j\)-request feasible in \(c\in X_{j-1}\) if it can be realized
there. Every vertex then lies in \(c\). At \(j=n+1\) this just asks
whether \(c\in X_n\) contains a word of the specified label.

The order on these requests is equality of labels at \(n+1\) and,
at \(j\), the weak map order on \(j\)-skeletons with vertex decorations
ordered as ungraded \((j+1)\)-requests. In particular the root can move.
This is a wqo by Section~\ref{sec:7.1}. Feasibility in a fixed \(c\)
is downward closed. Indeed, the weak map pulls back the \(j\)-classes
of a realizing skeleton. By induction each smaller local higher request
has a realization in its assigned \(j\)-class. The resulting root words
satisfy the \(j\)-edges, which depend only on these classes, and all
remain in \(c\).
For a fixed request feasibility is closed in \(c\), by compact
projection of the word assignments.

Consequently the infeasible \(1\)-requests with free root have a
finite forbidden basis. Each forbidden request fails in some \(V_r\).
Otherwise finite word witnesses for unbounded \(r\) would have joint
limits at the finitely many vertices along a subsequence. The
approximation property preserves every positive comparison in the
limit. The finite structures also have downward-closed feasibility,
by the same pullback argument.
Thus some \(V_r\) is exact on all normalized positive queries.
This argument alone does not tell us when to stop.

\par\smallskip\noindent\textbf{One list for all feasible requests.}
To recognize when \(V_r\) is exact, we seek one list witnessing the
feasibility of every tree it accepts. The choice of representatives
starts with all classes of the finite set \(X_0\). For each class \(c\)
retained at level \(j-1\) we consider the compact ordered fiber
\[
                 X_j(c)=\{d\in X_j:d\subseteq c\}.
\]
For \(d\) in this fiber, the ungraded \((j+1)\)-requests infeasible
in \(d\) form an upward set with a finite basis. The closed feasibility
sets of its generators miss \(d\). Their common complement is a
neighborhood \(O_d\) such that every higher request feasible in
any \(e\in O_d\) is feasible in \(d\).

Lemma~\ref{res:8.1} gives a root neighborhood at each point of the
fiber. By compactness finitely many of them cover it. The union
\(F_j(c)\) of the corresponding finite representative
sets thus suffices to relabel any increasing \(j\)-skeleton in the
fiber, preserving feasibility of the \emph{whole} local higher request
at every vertex. These are the classes we retain for the next step.
Up to \(j=n\) this involves only finitely many fibers, independently
of the grid.

We can now reverse the order and choose a sufficient grid as in
Section~\ref{sec:9.2}. At each \(j\) we also require that \(K_j\)
be at least the number of nonempty strict chains in each \(F_j(c)\).
All these lower bounds are already fixed. We claim that every ungraded
\(j\)-request feasible in a retained \(c\) has support at some word
in \(c\) in this grid with \emph{every} grade occurrence at its cap.

The proof is by downward induction from labels, where the assertion
is immediate. After relabeling a realizing \(j\)-skeleton in \(F_j(c)\),
induction gives at each vertex a word in its new class and a true
higher color supporting the local higher request. Let \(u\) be the
word at the root. For each \(j\)-child branch, the successive strict
increases on a path determine a chain starting at the assigned class
of the child. Each step leaves the chain unchanged or appends a class,
so this is a weak map into the tree of strict chains. In the image
tree each vertex carries all chosen higher colors mapped there. The
last classes witness the template above \(u\), and the chain bound
ensures that it fits \(K_j\). Hence every such branch belongs to
\(\mathcal L_j(\Pi_j(u))\). Equation \eqref{eq:10} attaches the full
profile at \(u\), proving the claim. Only the class \(c\) at index
\(j-1\) was prescribed for \(u\).

At \(j=1\), Section~\ref{sec:9.3} now gives a single finite list
supporting all feasible normalized positive queries after erasure
of grades. Conversely every tree so supported is feasible by
Proposition~\ref{res:3.1} and the basis argument of
Section~\ref{sec:finitebases}.

\par\smallskip\noindent\textbf{Stopping test.}
Every \(V_r\) accepts all feasible normalized positive trees, and
every checked list supports only feasible ones. Thus it suffices to
test the middle inclusion below. We enumerate pairs of a bound \(r\)
and a finite list passing the ordinary and cyclic checks, with the
path query omitted. We ask whether every normalized positive tree
accepted by \(V_r\) is supported by the list after grade erasure.

This is regular tree inclusion. On the first side a state records a
point and the incoming index. Its possible children are given by the
vector comparisons and the index order. On the second side the rows
supply root states and their grammars the states below, with grades
forgotten only after checking the list. Section~\ref{sec:2.5} gives
a finite test. The forbidden basis argument gives an exact \(V_r\),
and the construction in the fibers gives a list supporting every
feasible tree. Hence some pair passes. For any pair that passes we have
\[
 \{\text{feasible trees}\}\ \subseteq\ L(V_r)\
 \subseteq\ L(\text{list})\ \subseteq\ \{\text{feasible trees}\},
\]
on this domain. Projection of the labels back to the input \(\mu\)
is exact on both sides. Each vertex can choose its own refinement
while retaining its entire vector tuple. In particular, up to duplicate
points the projection of \(V_r\) is the structure built directly for
\(\mu\). A smaller bound suffices for \(\mu\) precisely when its tree
language for \(\mu\) is included in this projected language, since
refinement gives the reverse inclusion. These finitely many tests
give the least sufficient bound for \(\mu\).

\par\smallskip\noindent\textbf{Agreement edges cost no further tests.}
Suppose a normalized query with agreement edges has a solution in this
\(V_r\). Fix finite sets \(E_i\subseteq P_i\) at all indices. We shall
recover agreement on these sets by the same repetition argument that
characterized pointlike sets.

The construction of a positive tree is recursive. In the \(j\)-skeleton,
the connected components of the \(\sim_j\)-edges include isolated
vertices as singletons. Each component determines a list of the local
higher requests of its vertices. In place of the component we have
a \(\le_j\)-chain spelling this list \(|E_j|+1\) times, with the
higher requests recursively expanded on the copies. Each child chain
hangs from the end of its parent chain. At \(n+1\) only the label
remains. Copies of the original points solve this tree in \(V_r\).
Indeed, the \(j\)-vectors agree within a component, and moving the
root of a higher expansion within its component leaves every lower
vector unchanged. The positive tree thus has a solution in \(W\).

In each chain of this solution some full repetition is constant on
\(E_j\), since each test changes at most once. Selecting one such
repetition and proceeding recursively within the retained higher
requests may change the representative at a vertex, but higher chains
stay in its actual \(\sim_j\)-class. Every retained occurrence in a
parent precedes every retained occurrence in a child, so positive
edges between components still hold. We have obtained the labels,
all positive comparisons and agreement on every prescribed \(E_j\)
along the corresponding agreement edges.
Compactness of the product of word spaces for the original vertices
gives simultaneous agreement on all tests. The reverse implication is
restriction to finite tests. This proves the theorem, including the
least-bound assertion since positive queries are a subfamily. \qed

\subsubsection*{Consequences of the finite model theorem}

A set of labels at a vertex required in one \(\sim_n\)-class can
now be expressed by keeping one label there and attaching the others
by \(\sim_n\)-edges. This recovers the single-index tree problem even
with several labels per vertex. The free choice of root matters here.
Appendix~\ref{sec:C} exhibits the cost of fixing a class in the
certificate construction. No assertion here concerns graphs with
shared descendants or tests for a prescribed profinite root.

\par\smallskip\noindent\textbf{The exact unary bound.}
Over \(\{a\}\), let \(s\ge0\) be the shortest preperiod of
\(\mu(\varepsilon),\mu(a),\mu(a^2),\ldots\).
For every \(n\ge1\) the least common marker bound is
\[
                  s\quad\text{for }\ST,\qquad
                  \max(0,s-1)\quad\text{for }\DD .
\]
The period does not enter. Each label before the cycle occurs at
just one length. For each cyclic label choose a limit point of words
of that label with lengths tending to infinity. All these points
agree at every level. Indeed every unary language in either hierarchy
is finite or cofinite, by induction on the operations. A product of
nonempty factors with a cofinite factor contains a translate of that
factor and is cofinite.

A label has value equal to its length before the cycle and value
\(s\) otherwise. The index-one \(\ST\) vectors at bound \(s\)
order these values by size, since they record length thresholds.
For \(\DD\) and \(s\ge1\), bound \(s-1\) isolates each length
below \(s\) by using empty gaps, and tests length at least \(s\)
by requiring a nonempty final gap and empty earlier gaps. Hence
comparison forces equal values. This is automatic for \(s=0\).
In both cases higher comparisons force equal values by the zero-marker
tests. Assigning each vertex its unique finite word or the chosen
limit point for its cyclic label therefore realizes all edges at once.

Conversely, at any bound \(r<s\), the \(\ST\) vectors at index one
allow agreement of the labels at lengths \(s-1,s\), which the true
threshold \(s\) forbids. For \(\DD\), a bound \(r<s-1\) permits
a positive edge from length \(r+1\) to \(r+2\). Every matching
product has a nonempty gap that can be lengthened. Yet the exact
length \(r+1\) is a positive test and the source label occurs
only there. With least period \(p\ge1\) the image has size
\(m=s+p\), since multiplication by \(\mu(a)\) determines the next
label. Thus at each image size \(m\ge1\) the worst bounds are
\(m-1\) and \(\max(0,m-2)\), attained by truncating length at \(m-1\).

\par\smallskip\noindent\textbf{Chains of all lengths.}
For the Straubing--Th\'erien basis, \(P_n=\Sigma_n(<)\)
\cite[Theorem~13]{PZ19}. On paths with singleton markings this gives
an automaton for the entire chain language of a finite morphism
\(\alpha\). Place and Zeitoun observe after Fact~5.2 of~\cite{PZChains}
that Higman's lemma gives regularity without producing such an
automaton. To compare definitions, a chain in their sense has finite
word witnesses at each quantifier rank. Joint subsequential limits
preserve every positive test. Conversely, at each rank only finitely
many tests occur up to equivalence, by induction on rank over a finite
signature with a bounded supply of variables. Density gives finite
words matching their values and the labels of the profinite witnesses.

After refinement of \(\alpha\) and projection of the possible labels
of each vector back to \(\alpha\), the vectors serve as automaton
states. On reading a label the automaton may enter any occurring vector
allowing that label and containing the preceding vector. From a fresh
initial state only the label condition applies. All states accept,
including the initial state for the empty chain. The same finite family
of tests proves correctness simultaneously at all lengths.

\section{Executable algorithm and bounds}\label{sec:10}

Checking an answer requires no knowledge of the grid whose existence
we have proved. For a set of labels the evidence is a list certifying
pointlikeness or finite tests ruling it out. For the original automata
we must also account for the choices of labels from the input regions.

Using the Python standard library, \texttt{verify.py} implements the
main theorem and the finite model algorithm for both classical bases.
The general finite basis of Section~\ref{sec:finitebases} is a
mathematical extension. The searches have no preset cutoff on list
size or test precision. Short certificates and those found by exhaustive
search pass through the same checker. Section~\ref{sec:10.4} derives
a computable bound assuming unbounded time and storage.

\subsection{Data and interfaces}\label{sec:10.1}

An input specifies ST or DD, an integer level and a complete DFA by its
transition table, start state and final states. Rows index states and
columns index letters, both from zero, with no columns for the empty
alphabet. An array \texttt{against} specifies the DFAs to avoid in a
covering question. Its absence indicates membership.

The entry points \texttt{member} and \texttt{coverable} decide the
language questions. For a single nonempty set of labels,
\texttt{pointlike} returns evidence that \texttt{check\_answer}
can verify. At levels \(n>0\) a positive answer carries a finite list
even for a singleton. A negative answer carries a depth and marker bound,
with depth at most the requested level. At level zero the base test
suffices. We return below to the different evidence needed for a
verdict on the entire input.

The function \texttt{recognize} builds the reachable part of the simultaneous transition
monoid, augmented with letter sets, and the subsets of labels for the input languages. If
the alphabet has size \(a\) and the DFA state counts are \(q_1,\ldots,q_b\), the image size
\(m\) satisfies
\[
                              m\le 2^a\prod_i q_i^{q_i}.
\]
For individual morphism questions the multiplication table, generators and letter sets are
checked. It suffices to check \((xy)c=x(yc)\) for generators \(c\) on the right, along with
the unit and generation. Associativity follows by induction on the
length of a word for the rightmost argument. Large
DFA images use \texttt{ActionImage}, computing table entries by composing transformations
and taking unions of letter sets. Closure under right multiplication by the generators and
reachability from the identity ensure closure under every such product.

\subsection{Checking the positive list}\label{sec:10.2}

In the checker a node of sort \(j\) stores a label, grades \(h_{j+1},\ldots,h_n\) in
increasing index order and the \(n\) successor sets in edge-index order. Row roots have sort
zero. A set of possible starting states denotes a union of branch languages.

\par\smallskip\noindent\textbf{Ordinary inclusion.}
For inclusion in a synchronized product we consider the greatest
simulation between source states and tuples of factor states.
Related states must agree in sort, grades and multiplied label, and
each allowed source successor must have a permitted related tuple
of the same edge index. Inclusion holds precisely when every source
start has a related tuple of starts. This characterization relies
on each state admitting every finite list of permitted children,
including the empty list.

Indeed, a surviving pair simulates every finite tree by induction.
Conversely, trees witnessing failure of finitely many alternatives
at one source state can be combined by concatenating their lists of
children. Adding children preserves failure at the root. In the
computation by successive deletion, a label mismatch already fails
on a leaf. If a pair is deleted for lack of a response to some
source child, induction supplies a tree defeating each previously
deleted response there. Combining these trees gives a single child
defeating the pair at the parent. This proves exactness even for
a product of three languages.

\par\smallskip\noindent\textbf{Transfer.}
For transfer the possible outputs must refer to the \emph{same}
input tree. Accordingly, for each source state \texttt{Transfers}
computes summaries consisting of the vector of maximum input grades
(with \(-1\) for absence) and the \emph{set} of output options for
that tree. An option records an output state, its vector of maxima
and the largest index of a changed grade, zero if unchanged.

At a vertex of sort \(j\), the calculation starts with the root data
and incorporates child forests in descending order of index. Appending
a child takes componentwise maxima and combines output states only
along permitted grammar edges. Closure under this operation allows
arbitrary finite lists of children. After index \(k>j\) the assembled
tree is the local \(k\)-request. Its grade at index \(k\) occurs only
at the root, and the higher comparisons have already been checked.
Thus the largest change index and the two vectors decide the two
clauses defining \(\preceq_k\) in Section~\ref{sec:2.2} exactly.
Only options passing this test enter the next lower step. At sort
\(j\) itself there is no
further root test. The least closure under appending already obtained
child summaries of that sort is exact by induction on finite trees
and on the steps of the closure. Inclusion with transfer means that
every source summary has an allowed output start among its options.

\par\smallskip\noindent\textbf{Joined test.} For fixed input root states of \(D\) and \(R\),
a single output row and a single successor state for the old root must suffice for their
possible forests. To see why this is equivalent to Section~\ref{sec:2.4},
suppose each candidate pair fails some inclusion on a child language.
One witnessing child for each failure can be placed at the corresponding
input root, since the input states accept all these children together.
Transfers of distinct moved branches are independent, so the combined
input defeats every pair. The same argument applies to the one-root
tests. Consequently ordinary inclusion suffices for retained branches,
and transfer inclusion for moved ones.

For path universality the current subset initially contains all starts.
On reading \(m\), the states of label \(m\) in this subset contribute
their successors of sort \(n\) to the next subset. The prefix is rejected
if there is no matching state. Induction on prefixes identifies these
subsets with the possible continuations, so universality amounts to
the absence of a reachable rejection. The validity test and repeated
traversal share the nonempty label set stored before the first traversal.

\subsection{Finite batches in both searches}\label{sec:10.3}

The generator \texttt{certificates} enumerates the positive lists in
batches of increasing \(s+t+g\), where \(s\) counts grammar states,
\(t\) counts rows and \(g\) bounds all grades.
States are given sorts and the nodes and rules are enumerated by mixed radices. Omitting
grammars without a sort-\(n\) state loses no witness to the nonempty query. A bound for the
number at given positive \(s,t\) and nonnegative \(g\) is
\[
 t\, n^s \bigl(m(g+1)^n 2^s\bigr)^{s+t}
       \bigl(1+a+t+t^2+tn2^s\bigr)^t.
\]
The query gives \(t\) choices and the sorts give \(n^s\). Each state or
row specifies a label, at most \(n\) grades and a subset of the \(s\)
successors, whose sorts already determine their edge indices. A rule
chooses an atom, one earlier row, an ordered pair of earlier rows, or
an earlier row with an insertion index and a subset of middle starts.
This explains the last factor and overcounts ill-typed choices. For
one list the number of transfer summaries per state is at most
\[
             (g+2)^n\,2^{\,s(g+2)^n(n+1)}.
\]
Indeed each of the \(n\) input maxima has \(g+2\) choices including
absence. The output options are a subset of the triples of state,
maximum vector and change index. Simulation uses at most \(s^4\) pairs
for a triple product. These give effective bounds on
the finite checks by iterating the indicated finite sets to stabilization.

For negative evidence, \texttt{Tests} records, at level \(d>0\) and bound \(r\), all the
tuples of lower signatures of gaps and letters of a factorization with at most \(r\) marks.
The lower signatures use the same bound. At zero use the chosen base. Appending a letter
either extends the last gap or makes that letter the last marker with final gap empty. Thus
the signatures are states of a finite deterministic automaton. A bound on their counts is
\[
      q_0(r)=2,\qquad
      q_{d+1}(r)=2^{\sum_{\ell=0}^r a^\ell q_d(r)^{\ell+1}} .
\]
Every cell is in \(B_d\) by induction, since it specifies truth and falsity of finitely many
marked products of lower cells. Every finite list of \(B_d\)-languages is constant on the
cells for sufficiently large \(r\), by induction on expressions. More explicitly, increasing
the bound from \(r\) to \(r'\) refines each lower partition. The old
signature is recovered from the sets for marker counts \(0,\ldots,r\)
by projecting each gap signature to the old partition, with markers
unchanged. For any expression, the maximum number of markers at a
product node suffices. At that bound each gap condition is a union
of lower cells, so the tuple set decides every product and hence the Boolean
combination. A search of at most \(m q_d(r)\) reachable pairs of signature and label
therefore tests a finite obstruction. The implementation tries smaller depths as well, since
\(B_d\subseteq B_n\) for \(d\le n\). Every positive bound at depth \(n\) is eventually tried in the
absence of an earlier answer.

The program also tries short certificates. The subgroup test takes an
idempotent power of one target element, enumerates the units in that
local monoid and tests containment. The context test tries finitely many
such groups and left and right factors. At ST level one a further
constructor uses scattered subwords. For each nonempty letter set it
uses the elements \(peq\) over that set with \(e\) idempotent and
containing every letter of the set. They split as \((pe)(eq)\) in the
same set. For each new nonempty permission set the constructor
uses one nonempty representative word per nonidentity local label,
with this common permission. The representatives come from a search
tree and hence include their nonempty prefixes. Products of letter
rows give the word rows by the splitting just proved. Conversely, every
permitted root label contains every local letter and has a nonempty
local representative. Its word row therefore discharges the ST atom
test, with the entire permission still available. The constructor also closes the resulting subsets and
singletons under products. This terminates because there are at most
\(2^m\) subsets. Every proposed list must pass the ordinary checker.
If an automatic proposal fails, the algorithm continues the search.
Completeness uses only exhaustive enumeration.

The negative search visits \((d,r)\) with \(1\le d\le n\) and
\(r\ge1\) by increasing \(d+r\). Each step processes a reachable
pair or advances to the next finite search. After a finite head start
it resumes for one step after each rejected certificate. Each list and
each fixed \((d,r)\) require finitely many steps, so both searches
make progress. At a positive level a supplied \texttt{proposal}
requests a direct check. Rejection raises an exception and gives no
decision.

The examples in Appendix~\ref{sec:D} give an \((n+3)\)-state language in \(P_{n+1}\) outside
\(B_n\) for each \(n\ge1\), simultaneously for both bases. The function \texttt{instance}
constructs the lower-bound lists, including an insertion at every index. At \(n=5\) the two
target labels are distinguished by acceptance, and their joint pointlikeness is certified by
72 rows and 132 grammar states. The upper bound in the appendix is by marked products. The
general decision algorithm does not use the separation result for these examples.

\subsubsection*{Certifying a finite tree model}
For the two classical bases \texttt{tree\_model} implements
Section~\ref{sec:alltrees}. A point of \(V_r\) is a reachable
label--signature pair. The unique zero-marker tuple recovers the
entire lower signature, hence all the vectors can be read from
the highest one. At positive index \(i\), comparison is inclusion of
tuple sets separately for each marker count.

The stopping test uses the greatest simulation between points of
\(V_r\) and grammar states of the same label. The state sort gives
the incoming index. At each allowed outgoing index every successor
point must have a related partner among the permitted children of that
index. At the root each point must match some row of the same label
under the same successor condition.
This is exactly the required inclusion by the argument combining
failing children in Section~\ref{sec:10.2}. In particular a vertex
uses one point for all its children.

The checker verifies all rows with their grades, omitting the path
query. Only the inclusion test ignores grades. Starting from all pairs
of matching label, it deletes pairs violating the successor condition
until the relation stabilizes. What remains is the greatest simulation.
There are at most \(m q_n(r)s\) nonroot pairs and \(m q_n(r)t\) root
pairs. Comparisons can be tabulated for all pairs of points by reading
finite tuple sets. On a given query, the possible points at a vertex
are those of the specified label admitting a compatible point for each
child. Bottom-up evaluation with both inclusions on agreement edges
takes at most \(|V_r|^2\) pair checks per edge.

The enumeration sets \(r\) equal to the grade \emph{bound} \(g\).
Each list occurs for every sufficiently large \(g\), and refinement
preserves success at larger bounds. Even one reflexive \(n\)-edge
requires a state of sort \(n\), so the enumeration suffices.
A supplied bound and list can also be checked directly.

With a successful list fixed, binary search from zero through the
successful bound gives the least sufficient \(r\) for the supplied
image, which records the letter sets. If the original labeling
morphism has been augmented by the alphabet map, this minimum applies
to the augmented morphism. The minimum for the original morphism can
be smaller. As with the refinement of Section~\ref{sec:finitebases},
the projection and inclusion tests of Section~\ref{sec:alltrees}
recover the minimum for the original labels. The size bounds above concern individual
finite checks and give no advance bound on the first successful list.

\subsection{What is effective about the bound}\label{sec:10.4}

A finite batch of instances gives a \emph{uniform recursive bound} on
witness sizes. For given \(n,a,m\), the batch ranges over multiplication
tables of size at most \(m\), units, \(a\)-tuples of letter images and
letter-set maps satisfying generation and consistency in a monoid.
It includes both bases and every nonempty target set in each such
image. In round \(b=1,2,\ldots\), each outstanding instance is tested
against all lists with \(s+t+g\le b\) and the finite obstruction at
depth \(n\) with bound \(b\). The bound is the first round by which
every instance has been answered. It is zero for an empty batch
(in particular if \(m<2^a\)) or for \(n=0\), when the base test suffices.

Every round is finite by the displayed bounds, and Section~\ref{sec:9} proves that this
particular procedure halts. It gives a computable function of the three integers, with no
size-dependent advice. For each size \(k\le m\), at most
\(k^{k^2} k^{a+1} 2^{ak}\) choices of table, unit, generators and
letter sets precede the generation and consistency checks. For each
surviving image there are two bases and \(2^k-1\) targets. Together
with the finite checks above and the computable stopping round this
gives a recursive time bound for the batch procedure as well. The
implementation can instead stop per query as soon as the first evidence is found.

The function \texttt{witness\_bound} computes a sufficient round by running the per-query
program and rechecking the evidence, then taking the maximum cost found. It enumerates the
right actions of the generators, numbering elements by first discovery from the identity.
The distinct letter images have numbers \(1,\ldots,a\) because the letter-set map
distinguishes them. Two paths reaching the same element must induce the same right action on
every element. This consistency check and the letter-set check reconstruct the generated
multiplication table. Every input image admits this numbering. The pruning by masks is safe
because every one of the \(2^a\) letter sets occurs, so each missing set requires at least
one undiscovered element. A negative result at a lower depth works at depth \(n\) with the
same marker bound, since the zero-marker signature retains the entire lower state.

For example, at \(n=5,\ a=2,\ m=5\) this enumeration finds nine morphisms up to this
numbering. Both bases and all nonempty target sets give 526 instances. The program rechecked
92 positive lists and 434 negative results. The largest positive cost found was 104 and the
largest negative marker bound was 2. Increasing \(m\) to 6 gives 52 morphisms, 5,944
instances, 676 positive lists and 5,268 negative results. The largest costs were 167 and 2
respectively. These numbers describe the exhibited evidence, without a minimality claim.

This is an exhaustive bound. The proof gives no elementary or primitive-recursive estimate
for the stopping round, and no lower bound excluding one. In particular the height estimate
in Section~\ref{sec:4.3} and the stage bound in Lemma~\ref{res:4.1} do not by themselves
bound the widths in Lemma~\ref{res:9.1}.

\subsection{Checking evidence for an entire input}\label{sec:10.5}

The function \texttt{prove} returns a JSON object with the input automata, a verdict, and
evidence. The function \texttt{recheck} reconstructs the image from the automata and
performs only finite checks. The sign of the verdict is reversed relative to the
pointlikeness question.

For membership the checker uses the two label regions for the language and its complement.
For covering it uses the regions of \(K\) and every \(L_i\).

\begin{itemize}
\item A false verdict gives a target set meeting every region. At a
positive level \texttt{recheck} verifies pointlikeness by
Section~\ref{sec:2}, with one exception to the evidence required by
\texttt{check\_answer}. For a singleton the label itself suffices, so
the whole-input certificate may omit the list. At level zero the
checker tests agreement on the base directly.
\item A true verdict gives a finite list of pairs \((d,r)\) specifying signatures from
Section~\ref{sec:10.3}, with \(d\le n\). For every choice of one label from each region, at
least one indicated signature must separate that choice, meaning that no single cell meets
all its fibers. The common refinement of all the indicated partitions is a
\(B_n\)-partition. Every cell meeting \(K\) misses some \(L_i\), since otherwise its labels
would give a choice surviving all the tests. The cells meeting \(K\) therefore give an
actual cover, or their union gives the requested language in the membership case.
\end{itemize}

The empty list of tests denotes the one-cell partition. When there is no choice of labels,
for instance because one region is empty, its use is valid. When the input list of languages
to avoid is empty and \(K\) is nonempty, singleton choices obstruct every such test list, as
required.

\subsubsection*{Scope of the finite checks}

The tests compare signatures with direct enumeration of cuts on short words, compare the
transfer computation with explicit trees, and check products and restrictions in small
carriers. They include membership and covering instances, a finite enumeration of small
morphisms and mutations of a serialized nonmembership certificate. For the example in
Appendix~\ref{sec:D} the test supplies a constructed list and also checks the stored data.
It does not wait for exhaustive enumeration to find that list. The compactness, uniform
grade and width bounds, and termination for arbitrary inputs are proved in
Sections~\ref{sec:4}--\ref{sec:9}.

\appendix
\section{An explicit finite quotient for the grade bound}\label{sec:A}

The dependence on the size of a template is a delicate point in the proof. Here is a second
construction of the finite ordered quotient needed in Section~\ref{sec:7.3}. It gives a
numerical bound from \emph{finite descriptions} of the profiles being observed.
Appendix~\ref{sec:B} will give a direct width choice. Neither construction requires
computing the profile of a profinite word from that word.

The distinction between two kinds of choice matters. A vertex can require several colors at
once. A description of a language of templates can also allow several \emph{alternatives}
for that requirement. A vertex allowing either \(\{a\}\) or \(\{b\}\) need not allow
\(\{a,b\}\). A chain can use the two alternatives in any order while staying at that vertex.

\subsection{Complete colors and finite descriptions}\label{sec:A.1}

Fix a lowest index \(j\) and caps \(\beta_k\) for \(k>j\). All widths
may vary while these caps stay fixed. In the raw finite descriptions
of Section~\ref{sec:5.3}, a color specifies finite generators for each
downset coordinate. We denote the raw templates at \(r\ge j\) by
\(X_r\) and put
\[
          \widehat D_r=\mathcal D X_r .
\]
As in Section~\ref{sec:7.2} these are the inverse limits of the finite \(D_r\). In
particular they are compact metrizable ordered monoids. Write \(\widehat C_{n+1}=M\). The
set \(\widehat C_{r+1}\) of \emph{complete colors} has one copy of
\[
            M\times\prod_{k=r+1}^n\widehat D_k
\]
for each allowed vector \((h_n,\ldots,h_{r+1})\). Comparison requires
equal labels and vectors and inclusion in the remaining coordinates.
Multiplication is defined only at equal vectors. A raw color determines
a complete color by taking the downset of its generators in each
unrestricted coordinate. A complete color \(b\) restricts at any
widths \(g\) to a finite color \(\pi_g b\), which itself has a raw
description listing all its templates recursively. For raw \(a\) fitting \(g\),
\[
                 a\le b\quad\Longleftrightarrow\quad
                         a^g\le\pi_g b .                       \tag{A1}\label{eq:A1}
\]
Here \(a^g\) is evaluation in the finite grid. Indeed each generator of \(a\) must belong to
the corresponding downset in \(b\), which is exactly what the finite restriction tests. This
is also \eqref{eq:8} applied at all larger widths. In particular for fixed raw \(a\) this
comparison is clopen in \(b\). Two complete colors compare exactly when they compare in
every finite projection.

A \emph{presentation} at \(r\) is a finite forest, possibly empty. Each vertex carries a
finite nonempty family of alternatives. Each alternative is a finite nonempty set of
complete colors from \(\widehat C_{r+1}\). A raw template maps to a presentation when it
maps weakly to one tree of the forest and, at every source vertex, its marking is dominated
by one alternative at the image vertex. Domination means that each source color is below
some color of that alternative. Distinct source vertices can choose different alternatives
at the same image. Denote the resulting downset of raw templates by \([P]\).

The complete colors in this definition can themselves be described finitely.

\begin{lemma}\label{res:A.1}
Every \(s\in\widehat D_r\) has a presentation \(P\) with \(s=[P]\), recursively using finite
presentations for its complete colors' coordinates.
\end{lemma}

\begin{proof}
By Section~\ref{sec:7.1}, a downset of trees under weak maps over a
wqo \(Y\) has a description by a finite forest with vertex labels
in \(\mathcal D Y\). Indeed, the rooted subtrees of a finite forbidden
basis determine the states, and the strict chains of states give the
forest. This step uses only the wqo property for finite trees over \(Y\).

Here \(Y\) consists of the finite nonempty sets of raw higher colors
ordered by domination. Each downset of \(Y\) is a finite union of
families of all nonempty finite subsets of some downset \(V\) of raw
higher colors. For each forbidden finite set, one of its members must
have its upset avoided. Each choice of such members gives an intersection
of allowed sets. It remains to describe \(V\).

The raw higher colors form, up to mutual domination, a finite disjoint sum over their labels
and vectors of products of the finite-subset orders \(\mathcal F(X_k)\), \(k>r\). Downsets
of these products are finite unions of rectangles by the finite forbidden basis argument of
Section~\ref{sec:7.1}. In each coordinate a downset of \(\mathcal F(X_k)\) is a finite union
of \(\mathcal F(V_k)\) with \(V_k\in\widehat D_k\). Distributing these
finite unions gives rectangles, each consisting precisely of the raw
colors below a single complete color with coordinates \(V_k\). Thus
each nonempty \(V\) determines a finite nonempty alternative of complete
colors. Empty choices contribute nothing, and each occurring state
has a nonempty permission. If there is no accepting state the empty
forest represents the downset. The same construction describes each
\(V_k\) recursively, terminating at \(M\) since the indices strictly
increase.
\end{proof}

\subsection{A finite test for inclusion}\label{sec:A.2}

For two presentations write \(P\to Q\) if each tree of \(P\) maps weakly into one tree of
\(Q\) so that \emph{each} alternative of a vertex is dominated by \emph{some one}
alternative of its image. The vertex map must be common to all those alternatives. The
choices of dominating alternatives may differ.

\begin{lemma}\label{res:A.2}
For all presentations,
\[
                     [P]\subseteq[Q]\quad\Longleftrightarrow\quad P\to Q .
                                                                    \tag{A2}\label{eq:A2}
\]
\end{lemma}

\begin{proof}
A map implies inclusion by composition. For the converse, fix a tree
\(T\) of \(P\). If \(Q\) is empty, finite projection already gives a
raw one-vertex counterexample. Otherwise let \(N\) be the largest size
of a tree of \(Q\). The difficulty is that all alternatives at a vertex
of \(T\) must have the same image vertex in \(Q\).

Consider cofinal increasing widths \(g_\ell\), for instance all widths
equal to \(\ell\). At each vertex of \(T\) a chain spells a list of
its alternatives \(N\) times. Each occurrence carries as raw marking
the projections at \(g_\ell\) of all colors in its alternative, and
the child chains hang from the end of the parent chain. There is no
outer width restriction on this raw tree. It maps to \(T\) by
\eqref{eq:A1}, hence to \(Q\).

Along each chain the image vertex increases strictly at most \(N-1\)
times. Some copy of the whole list therefore has constant image.
Selecting one such copy at each original vertex gives a weak map on
\(T\), a target alternative for each alternative and a dominating
target color for each color at the projected precision. Finiteness
allows us to pass to an infinite subsequence on which the target tree,
the vertex map, the alternatives and the color choices are fixed.
By \eqref{eq:A1} and cofinality the inequalities hold between complete
colors. This proves \(T\to Q\).
\end{proof}

It follows that inclusion of presented elements is decidable directly on the finite
descriptions. The comparisons of complete colors in \eqref{eq:A2} reduce to inclusion at
strictly higher indices. In particular \eqref{eq:A2} has no test on profinite words.

\subsection{Computing the product}\label{sec:A.3}

The product of alternatives \(A,B\) consists of the products \(ab\)
of colors with equal grade vectors. A pair of vertices carries all
nonempty products of their alternatives. The pairs with at least one
such product inherit the componentwise ancestor order, including
comparisons across discarded pairs. The presentation \(P\otimes Q\)
is the unfolding of this finite partial order into a forest of strict
chains starting at every possible pair, each labeled at its endpoint.
The order and the forest give the same weak-map tests, since equality
leaves a chain unchanged and a strict increase appends its endpoint.

\begin{lemma}\label{res:A.3}
This construction gives the actual inverse-limit product,
\[
                        [P\otimes Q]=[P]\,[Q].                   \tag{A3}\label{eq:A3}
\]
\end{lemma}

\begin{proof}
It suffices to prove equality in every finite projection. At widths
\(g\), \eqref{eq:A1} identifies membership of a finite template \(T\)
in \(\pi_g[P]\) with the existence of a weak map into \(P\) using
the projected colors of its alternatives.

If \(T\) belongs to the product of the restrictions, the exact-shape
characterization of Section~\ref{sec:5.1} gives two factor maps on
the shape of \(T\). At each vertex the selected alternatives have
nonempty product covering the marking, since restriction commutes
with multiplication of complete colors. The maps therefore pair up
to give a map into the product order.

Conversely a map into that order supplies at each source vertex two
alternatives whose product covers its marking after projection.
Their projected markings on the source shape give factor templates
in the respective restrictions and their product dominates \(T\).
This proves equality at every finite coordinate.
\end{proof}

In particular one must retain the order when removing a vertex without a compatible grade
pair. Deleting the comparisons that passed through such a vertex could destroy a legitimate
product.

\subsection{Finite quotients that recognize specified upper conditions}\label{sec:A.4}

\begin{proposition}\label{res:A.4}
Given finitely many elements of \(\widehat D_j\) by presentations, one can construct a
finite ordered monoid \(Q_j\) and a monotone homomorphism \(\phi_j:\widehat D_j\to Q_j\)
with the following properties.

\begin{enumerate}
\item For every specified goal \(d\) and every \(s\),
   \[
                \phi_j(s)\ge\phi_j(d)\quad\Longrightarrow\quad s\supseteq d .
                                                               \tag{A4}\label{eq:A4}
   \]
\item For every \(q\in Q_j\), the condition \(\phi_j(s)\ge q\) is closed in \(s\). Its
inverse image along \(P^\infty(x)\) of Section~\ref{sec:7.2} is closed in \(x\).
\item The construction and its size bound use only the finite presentations and the finite
label and grade data.
\end{enumerate}

\end{proposition}

\par\smallskip\noindent\textbf{Construction.}
To recognize the given goals we also need to recognize the presentations
occurring recursively in their coordinates. This is a finite collection.
For \(r\ge j\) let \(L_r\) be the largest size of a tree at index \(r\)
in this collection, with a minimum of 1. The construction proceeds
in descending order of \(r\).

For complete colors at \(r+1\), write \(\psi\) for the map retaining the label and vector
and applying the already constructed \(\phi_k\) to coordinates \(k>r\). At the top it is the
identity on \(M\). Let \(Z\) be the resulting finite set of colors, with the same convention
on multiplication at equal vectors. By induction the map is monotone, preserves these
products, and reflects domination of each complete color occurring in a collected
presentation at \(r\). Each condition \(\psi(c)\ge z\) is closed.

Our tests are all single trees of at most \(L_r\) vertices with families
of alternatives over \(Z\), ordered by the map relation in
\eqref{eq:A2}. For \(s=[P]\) let
\[
                \phi_r(s)=\{T:T\to\psi P,\quad |T|\le L_r\}.
\]
Here \(\psi P\) means replacing every color by its image. By \eqref{eq:A2} and monotonicity
this is well-defined and monotone. Its range is exactly the finite family of all downsets of
these tests. Indeed each \(z\in Z\) has a preimage. For any prescribed
downset, lifting individual colors in the forest of its trees gives a
presentation whose projection is that very forest. It accepts exactly
the given downset of tests, including the case of the empty downset.

Multiplication on these downsets is the synchronized product on a test shape, with
alternatives as in Section~\ref{sec:A.3}. Explicitly a test \(T\) passes for a product if
two passing tests on its exact shape have pointwise products of their families dominating
the families of \(T\). Indeed, a map into the projected product order
gives two maps, each pulling the entire families at its images back to
the shape of \(T\). Conversely two such maps pair up, and domination
ensures that each used pair survived
deletion. This uses \eqref{eq:A3} and preservation of matching vectors by \(\psi\). It
proves that \(\phi_r\) preserves products. Associativity and the identity on its range
follow by surjectivity. The order is compatible by the exact-shape test.

For a collected goal \(d=[P_0]\) every projected tree of \(P_0\) is a test in \(\phi_r(d)\).
If all these tests hold for \([P]\), their maps into \(\psi P\) give maps of the original
trees into \(P\), since \(\psi\) reflects domination of every required color. This proves
\eqref{eq:A4} by \eqref{eq:A2} and completes the algebraic induction.

\par\smallskip\noindent\textbf{Closedness.} Fix a single test \(T\).
A lift \(\widetilde T\) replaces every occurrence of a color \(z\) by
a complete color \(c\) with \(\psi(c)\ge z\). The choices are independent
even for repeated occurrences. We claim that
\[
           T\in\phi_r(s)\quad\Longleftrightarrow\quad
           \exists\,\widetilde T\quad [\widetilde T]\subseteq s .
                                                               \tag{A5}\label{eq:A5}
\]
Indeed, a map witnessing the left side supplies the choices from its
target alternatives. In the other direction \eqref{eq:A2} gives a
map whose projection witnesses the left side. The choices range over
a fixed finite product of compact spaces with closed conditions by
induction. For each raw template \(U\),
membership in \([\widetilde T]\) is clopen in those choices by \eqref{eq:A1} and the finite
number of maps. Thus the implication
\[
                     U\in[\widetilde T]\ \Longrightarrow\ U\in s
\]
is closed in the choices and \(s\). For \(s=P^\infty(x)\), the same implication is closed in
the choices and \(x\) by Section~\ref{sec:6}. Intersection over all
raw \(U\) followed by projection along the compact choice space now
gives closedness for one test. Finite intersection gives every upper
condition. This argument needs no continuity into a discrete finite monoid.

\par\smallskip\noindent\textbf{Size.} One can use the following coarse bound recursively,
starting at \(r=n\) with empty product 1.
\[
  z_r=|M|\prod_{k=r+1}^n(\beta_k+1)b_k,\qquad
  b_r=2^{\displaystyle\sum_{\ell=1}^{L_r}
                     (\ell-1)!\,(2^{\,2^{z_r}})^\ell}.           \tag{A6}\label{eq:A6}
\]
Indeed \(|Z|\le z_r\), a vertex has at most \(2^{2^{z_r}}\) possible families and at size
\(\ell\) one may use parent arrays with \((\ell-1)!\) choices. Taking all subsets of tests
bounds the number of downsets. In this count one may replace
\((\ell-1)!\) by the smaller of that number and the Catalan number
\(\binom{2\ell-2}{\ell-1}/\ell\). Indeed, ordering the children costs
nothing for a weak map, and the depth-first edge traversal encodes a
plane rooted tree by a balanced parenthesis word of length \(2\ell-2\).
The exact size is the number of antichains, including the empty one,
in the finite poset obtained by identifying mutually dominating tests.
These are precisely the sets of maximal elements of the downsets in
the range. This proves the proposition. \qed

\par\smallskip\noindent\textbf{The quotient for the specified goals.}
The construction also makes the context quotient of
Section~\ref{sec:7.2} effective from presentations. In the finite
range of \(\phi_j\), the preorder of implication in every two-sided
context for each predicate \(z\ge\phi_j(d)\), with \(d\) a goal,
gives a quotient by mutual implication. Since \(\phi_j\) is onto and
\eqref{eq:A4} gives equivalence by monotonicity, the pulled-back
preorder is exactly implication in all contexts for the original
predicates \(s\supseteq d\). The new map still satisfies
\eqref{eq:A4} by the identity context. Its upper conditions pull back
to upper sets of the old finite range, so closedness is preserved.
This gives the smallest possible range for these goals. Indeed,
any other monotone homomorphism satisfying \eqref{eq:A4} preserves
and reflects the goal predicates. An inequality between two images
then implies every required contextual implication, so the other
image maps onto this quotient by a monotone homomorphism.

\subsection{Application to a fixed word}\label{sec:A.5}

By Lemma~\ref{res:A.1} the single goal \(P^\infty(u)\) at fixed \(u,j,\beta\) has a finite
presentation. Proposition~\ref{res:A.4} therefore supplies all that
Section~\ref{sec:7.3} needs, namely a multiplicative monotone quotient,
\eqref{eq:A4} and the two closed upper conditions. Indeed, in an
auxiliary stage at \(Q_j\) we seek for each last value \(q\) a lift
\(s\in\widehat D_j\) with \(q\le\phi_j(s)\) and the required finite
restriction in the actual stage. This property is closed by compact
projection and preserved by products and decreases. At an
idempotent triple one can first take factorial powers of \(s\) and a limit, preserving the
upper condition, then use \(sP^\infty(p)s\) with the powered \(s\). Thus \eqref{eq:12} holds
at every stage. At \(\delta(Q_j)\) Section~\ref{sec:4.2} gives the goal value in the quotient
for every true higher color at \(u\). Reflection gives the full profile after finite
restriction. Pruning handles higher caps other than \(\beta\), and
\eqref{eq:10} handles a smaller sufficient cap at the index itself.

Consequently \(\delta(Q_j)\le |Q_j|-1\le b_j-1\) in \eqref{eq:A6},
and \(b_j-1\) is an admissible value of \(H(u,j,\beta)\) in
Lemma~\ref{res:7.1}. This is an explicit size estimate \emph{relative to a presentation of
the goal}. Computing that goal for arbitrary profinite input is unnecessary for the
two-search algorithm. In particular \eqref{eq:A6} alone does not give a bound in terms of
DFA size.

\section{A finite width for the retained predecessor}\label{sec:B}

This appendix gives a direct proof of Lemma~\ref{res:9.1}. Its bound is a maximum over
finitely many comparison classes. At each of these classes \emph{one template with a
specified root} suffices for arbitrary simultaneous old demands. The choice of classes
precedes every choice of a lower grid. Appendix~\ref{sec:C} shows why restricting the new
witness to the original class would be false, even for idempotents of the actual word space.

\subsection{A finite template for a given class}\label{sec:B.1}

Fix \(i>1\) and write \(h=i-1\). Only the data of the sufficient
grid at indices \(i,\ldots,n\) are fixed, so \(C_i\) and its closed
truth conditions are already determined. For \(X=W/{\sim_h}\) and
the projection \(\rho:W\to X\), let
\[
 A(c)=\{a\in C_i:\text{some }x\in c\text{ has true color }a\}.
\]
Each membership condition is closed in \(c\) by compact projection. Each \(A(c)\) is
nonempty by successive use of \eqref{eq:10} from the top down to \(i\).

Let \(\Theta(c)\) consist of all finite templates over \(C_i\), with \emph{no width cap at
\(h\)}, satisfied by classes increasing above \(c\). A marking at a vertex assigned \(x\)
must be a subset of \(A(x)\). This is a downset for the order of Section~\ref{sec:5.1}. Each
individual membership condition is closed in \(c\) by compactness of the finite tuple of
class witnesses. At any width \(K_h\), the restriction to templates of that width or smaller
is exactly \(\Pi_h(u)\) for any \(u\in c\).

The underlying trees are wqo by Section~\ref{sec:7.1} over the finite
alphabet of nonempty subsets of \(C_i\). Thus the complement of
\(\Theta(c)\) has a finite forbidden basis \(\mathcal B_c\).
Let \(b(c)\) count the different rooted subtrees of trees in this basis,
including the trees themselves. A rooted subtree consists of a vertex
and all its descendants, with inherited markings. We allow \(b(c)=0\).

\begin{lemma}\label{res:B.1}
There is a template \(T_c\) satisfied with root class exactly \(c\), with root marking
\(A(c)\), such that
\[
               \Theta(c)=\downarrow T_c,\qquad
               |T_c|\le 2^{\,2^{b(c)}}.                        \tag{B1}\label{eq:B1}
\]
The sizes in \eqref{eq:B1} count vertices. The downset uses unrestricted finite templates.
\end{lemma}

\begin{proof}
The forbidden basis first gives a finite set of states. At each vertex
of a tree in \(\Theta(c)\) the state consists of those among the
\(b(c)\) listed subtrees that admit a weak map into the subtree rooted
there. The occurring states are ordered by reverse inclusion. Each
state allows all markings seen at its occurrences and all smaller
nonempty markings, a finite nonempty family of alternatives.

Membership in \(\Theta(c)\) is equivalent to the existence of an
increasing map to these states with an allowed marking at each image.
One implication follows from the definition of the states. For the
other, any listed tree mapped with root at state \(s\) belongs to
\(s\). Indeed, some occurrence of \(s\) has a marking dominating the
root marking. By induction each immediate child subtree belongs to
its image state and hence to \(s\). They can all be attached
independently below this occurrence, with equality of vertices allowed.
Thus no forbidden tree maps, and composition excludes every tree
outside \(\Theta(c)\).

Unfolding the states into the forest of all strict chains, each with
the alternatives of its last state, preserves the accepted trees.
To obtain a single template we need one marking at each vertex.
For an arbitrary downset the union of its alternatives could allow
new trees. Here we can realize the alternatives together in one class.

Indeed, in each tree of the forest a vertex can be expanded into a
chain cycling through all its alternatives, with the child chains
attached at the end. For any finite number of cycles the expanded
tree maps to the states, hence is satisfied above \(c\). Given a
finite list of \(P_h\)-tests, more cycles than tests ensure that some
complete cycle on each chain is constant on the list, since each test
changes at most once. We select such a cycle separately for each
vertex. Every selected occurrence lies below every selected occurrence
of each child in the actual class order, independently of the tests.

As increasing lists exhaust \(P_h\), the selected classes at the
finitely many alternative occurrences converge jointly along a
subsequence. Closedness preserves the colors, the lower bound \(c\)
and all comparisons between vertices. At each vertex the limiting
classes agree on all tests and hence coincide. This common class
satisfies the union marking. Here we have used the semantic definition
of \(\Theta(c)\).

The trees so obtained can all hang from a new root marked \(A(c)\)
at class \(c\). The resulting \(T_c\) is satisfied, and every member
of \(\Theta(c)\) maps to it since the original state map unfolds along
the strict increases on each path. Downward closure gives the converse.
There are at most \(2^{b(c)}\) states. For \(s\) states there are at
most \(2^s-1\) nonempty strict chains, since a chain is determined by
its subset of states. This counts all vertices before the extra root
and proves \eqref{eq:B1}.
\end{proof}

A smaller unfolding is sometimes possible. Let \(k\) count only the
listed subtrees occurring in at least one state. This excludes the
forbidden trees themselves. The states are subsets of a \(k\)-element
set. It suffices to start at inclusion-maximal occurring sets and
follow only cover relations among occurring sets, in order of
decreasing inclusion. Indeed, the initial image can be reached from a
maximal state and each strict decrease extended to a saturated path.
The weak map may skip the added vertices, so the forest accepts the
same trees and the argument for unions still applies.

For a fixed final set missing \(r\) elements, every path to it is a
maximal chain among its occurring supersets. It extends to a maximal
chain in the full Boolean interval. Two paths cannot extend to the
same chain, since intersection with the occurring sets recovers the
path. The interval has \(r!\) maximal chains. Counting vertices by
their final sets gives
\[
     |T_c|\le 1+\sum_{r=0}^k\binom{k}{r}r!
             =1+k!\sum_{s=0}^k\frac1{s!}.
\]
The extra vertex is the prescribed root. This includes \(k=0\).
Thus one may use the smaller of this bound and \eqref{eq:B1} at each
center in \eqref{eq:B2}.

\subsection{Neighborhoods chosen before the lower grids}\label{sec:B.2}

For each \(c\in X\) we need an open neighborhood \(O_c\) in which
every \(d\in O_c\) satisfies the following three conditions.

\begin{enumerate}
\item \(A(d)\subseteq A(c)\).
\item \(\Theta(d)\subseteq\Theta(c)\) at all widths simultaneously.
\item For every \(j<h\), every sufficient completion of the grid and every \(x\in d,\ y\in
c\), each branch in \(\mathcal L_j(\Pi_j(x))\) transfers in its own grid to a branch in
\(\mathcal L_j(\Pi_j(y))\), in the sense of Section~\ref{sec:2.2}.
\end{enumerate}

For condition 1, the finitely many color conditions false at \(c\)
remain false on a common neighborhood by closedness. For condition 2
the same argument applies to the members of \(\mathcal B_c\).
Downward closure of \(\Theta(d)\) then gives the full inclusion.
Neither neighborhood involves any lower parameters.

For condition 3, branch transfer in Section~\ref{sec:8.2} with cutoff
\(n\) gives each representative \(z\in c\) an open neighborhood
working simultaneously for the finitely many \(j<h\). Their union
\(U\) contains the entire class. Since \(\rho\) is closed,
\(X\setminus\rho(W\setminus U)\) is an open neighborhood of \(c\).
Every representative of a class in it lies in a chosen neighborhood
and hence admits transfer to its center \(z\). For every \(y\in c\)
we have \(z\sim_j y\) when \(j<h\), so \(\Pi_j(z)=\Pi_j(y)\) in
every grid. This proves condition 3. The uniformity over \emph{all}
grids in Lemma~\ref{res:8.2} is essential here. Appendix~\ref{sec:A}
gives an alternative finite quotient for its grade bound.

Compactness gives a finite subcover \(O_{c_1},\ldots,O_{c_s}\) of \(X\).
Our threshold is
\[
                    K_*=\max_{1\le a\le s}|T_{c_a}|
                  \ \le\ 2^{\,2^{\,\max_a b(c_a)}} .             \tag{B2}\label{eq:B2}
\]
No cap or width below \(i\) has yet been chosen.

\subsection{One class for the two words in the side test}\label{sec:B.3}

\begin{proposition}\label{res:B.2}
Every \(K_h\ge K_*\), with any completion to a sufficient grid, satisfies all the
requirements of Lemma~\ref{res:9.1}.
\end{proposition}

\begin{proof}
Let \(D,R\) be an arbitrary pair in the side test of the old row of
Section~\ref{sec:9.1} at \(p\), with true idempotent color \(a_i\).
By the argument giving \eqref{eq:13}, the entire \(i\)-request obtained
from \(D\), including all its higher data, is supported by a true color
\[
                      a_i'=(a',\Pi_i(v_0),G_i)
\]
at some \(v_0\) with \(p\le_i v_0\). Hence \(p\sim_h v_0\), so the
two colors \(a_i,a_i'\) occur in the same class \(d=\rho(p)\).
For any center \(c\) of the finite subcover with \(d\in O_c\),
condition 1 gives \(a_i,a_i'\in A(d)\subseteq A(c)\).

In particular \(a_i'\) is true at some \(v\in c\). This color still
supports the \emph{whole} \(i\)-request of \(D\), since support depends
only on the color. Successively adjoining \(\Pi_j(v)\) with grades
\(G_j\) for \(j=h,h-1,\ldots,1\) extends \(a_i'\) to a true row at
\(v\) by \eqref{eq:10}.

Its \(h\)-permission contains \(T_c\) by \eqref{eq:B1} and
\eqref{eq:B2}. The retained old root maps to the root of \(T_c\),
where \(a_i\) supports its entire local \(i\)-request. Each old
\(h\)-child branch expands a template in \(\Theta(d)\), which maps
to \(T_c\) by condition 2 and \eqref{eq:B1}. Composition with the
expansion map preserves support by domination of colors. The image
of the child root is a descendant of the root of \(T_c\) or the
root itself. Thus one template accommodates the old root and all
its \(h\)-children, with grades from index \(i\) up unchanged.
The representatives witnessing the two colors in \(c\) may differ.
Their common class gives the required predecessor comparison.

For \(j<h\), condition 3 with \(x=p,\ y=v\) transfers all moved
branches. These are the only changes inside old branches. The row
at \(v\) therefore supports the join and belongs to the true set
\(\mathcal T_*\) of this very completion.
\end{proof}

In particular this argument does not take a limit of proof rows from different grids. It
takes the finite cover once at the fixed upper data, then constructs each row in the chosen
finite grid. The numerical bound \eqref{eq:B2} is relative to the indicated finite bases and
subcover. It does not presume a way to list the comparison classes. The terminating
enumeration of Sections 9--10 needs none of these data.

\section{A sharp obstruction at a prescribed class}\label{sec:C}

The freedom to change the comparison class in Appendix~\ref{sec:B} is essential. We give a
counterexample \emph{in both word hierarchies} to the stronger requirement that the new
supporting row be at the old class. It uses one fixed alphabet and one fixed aperiodic recognizing
morphism for each index, even as the required width grows. It also explains the distinction
between a problem at a prescribed root and the existence question needed for pointlikeness.

The fixed-slice argument has a precursor in~\cite[Proposition~6.2]{Li}.
There the parity of marked blocks shows that a finite-depth
approximation to a common class above a given word need not stabilize
uniformly in the word. Here a first-hit test gives an aperiodic
recognizer. We start at an idempotent and exhibit a particular
insertion whose retained branch costs exactly one extra vertex.

\begin{theorem}\label{res:C.1}
Fix \(j\ge2\) and put \(n=i=j+1\). There is a DFA with \(2j+2\) states over \(j+4\) letters
with the following property for either basis. Use its transition action with alphabet masks,
fix \(K_i=1\) and any sufficient \(G_i\). For every \(m\ge1\) there is an idempotent
\(p_m\in W\) and a semantic insertion of Section~\ref{sec:9.1} at \(i\) in a grid with
\(K_j=m\). For some input \(D,R\) of its side test, the following assertions hold.

\begin{itemize}
\item The old row supports \(R\), and the middle \(D\) belongs to \(Z\).
\item No true row at any \(v\) with \(p_m\le_j v\) supports the joined request, for
\emph{any} allowed choices of the new grades. This includes every \(v\sim_j p_m\).
\item With width \(m+1\) at \(j\), the same joined branch can be supported at \(p_m\). Thus
precisely one additional template vertex is necessary and sufficient there.
\end{itemize}

The other caps can always be chosen sufficient. As a separate consequence, the language of
this DFA is in \(P_{j+1}\setminus B_j\).
\end{theorem}

\subsection{Two comparable words that change a test}\label{sec:C.1}

We first construct a comparison at which membership in a positive
test changes. Our alphabet \(A\) consists of the distinct letters
\(a,c,e_2,\ldots,e_j,b_0,b_1,d\). Let \(\Gamma_1=\{a,c\}\) and
\(\Gamma_k=\Gamma_{k-1}\cup\{e_k\}\). Over the whole alphabet let
\[
 H_1=A^*a A^*,\qquad
 H_k=A^* e_k\,(\Gamma_{k-1}^*\setminus H_{k-1})\, e_k A^*
                   \quad(2\le k\le j).
\]
One-letter tests put every subalphabet restriction in \(B_1\), so \(H_k\in P_k\). In a word
over \(\Gamma_k\) the two indicated occurrences of \(e_k\) must be consecutive among its
\(e_k\)'s.

Write \(x^{\omega-1}=\lim_{t\to\infty}x^{t!-1}\). These powers stabilize in each finite
quotient and \(x^{\omega-1}x=x^\omega\). Define
\[
 \begin{aligned}
  T_1&=c^\omega,\qquad Z_1=T_1 a T_1,\\
  L_k&=Z_{k-1}e_k,\qquad T_k=L_k^\omega,\\
 V_k&=L_k^{\omega-1}T_{k-1}e_k,\quad Z_k=T_k V_k T_k
                                \qquad(2\le k\le j).
 \end{aligned}                                                     \tag{C1}\label{eq:C1}
\]
Then
\[
        T_k\le_k Z_k,\qquad T_k\notin H_k,\qquad Z_k\in H_k .       \tag{C2}\label{eq:C2}
\]
For \(k=1\), \(a\le_0 T_1\) holds in both bases and \eqref{eq:1}
applies to the idempotent \(T_1\). For \(k>1\), multiplicativity of
the preceding comparison gives
\[
             V_k\le_{k-1}L_k^{\omega-1}Z_{k-1}e_k=T_k .
\]
Equation \eqref{eq:1} at the idempotent \(T_k\) now gives the desired
comparison. In \(T_k\) every completed internal gap between consecutive
\(e_k\)'s is of type \(Z_{k-1}\), whereas in \(Z_k\) the inserted
\(T_{k-1}\) gives the required gap. More precisely, replacing every
exponent \(\omega,\omega-1\) in \eqref{eq:C1} by \(t!,t!-1\) for
\(t\ge2\) makes this an induction on gaps in finite words. These
evaluations converge to \eqref{eq:C1}, since in each finite quotient
the inner values and then the indicated powers stabilize. Clopenness
gives \eqref{eq:C2}. The factor \(L_k^{\omega-1}\) avoids any
assumption that \(L_k^{\omega+1}=L_k^\omega\) in the free profinite monoid.

\subsection{The fixed DFA and the idempotents}\label{sec:C.2}

Before the first \(d\), or throughout the word if there is no \(d\),
each \(b_0\) or \(b_1\) closes a block over \(\Gamma_j\).
A hit is a completed block in \(H_j\), so a final incomplete block
does not count. The language \(K\) consists of the words for which a
\emph{first} hit exists and closes with \(b_0\).

On \(\Gamma_1\) two states record whether \(a\) has occurred. The
machine for \(H_k\) adds two states to that for \(H_{k-1}\), an
initial state waiting for the first \(e_k\) and a success state
absorbing \(\Gamma_k\). The first \(e_k\) starts the lower machine.
Each further \(e_k\) leads to success if the completed gap fails the
lower test, and otherwise restarts the lower machine. This gives
\(2k\) states. The machine for \(K\) starts as for \(H_j\) and adds
absorbing states for acceptance and rejection. A hit determines the
outcome by its closing letter, a nonhit resets the machine, and \(d\)
while the outcome is pending forces rejection.

The transition monoid is aperiodic. For the two-state base the claim follows from the
identity and constant actions. At a new stage any word with no new delimiter fixes the extra
states and uses the lower action. A word with a new delimiter sends all nonabsorbed states
either to absorbing outcomes or to one common state computed from the suffix after the last
delimiter. Iterating once more from that common state either fixes it or reaches an
absorbing outcome. The same reasoning applies to the final stage, counting \(d\) among its
delimiters. Alphabet masks preserve aperiodicity. Write \(\mu\) for the resulting finite
morphism.

For \(m\ge1\) let \(s_r=b_{(m-r)\bmod 2}\) for \(1\le r\le m\), so the last marker is
\(b_0\). Our idempotent is obtained from
\[
                 U_m=T_j s_1 T_j s_2\cdots T_j s_m d,\qquad
                 p_m=U_m^\omega .
\]
For \(0\le\ell\le m\) let \(U_{m,\ell}\) be the word obtained by
replacing just the last \(\ell\) copies of \(T_j\) in \(U_m\) by
\(Z_j\), and let
\[
                      x_{m,\ell}=U_{m,\ell}U_m^{\omega-1}.
\]
We have the increasing chain
\[
           p_m=x_{m,0}\le_j x_{m,1}\le_j\cdots\le_j x_{m,m} .    \tag{C3}\label{eq:C3}
\]
Indeed exactly one factor changes at each step, as in \eqref{eq:C2}. The first \(d\) ends
the only segment used for the test. At \(\ell=0\) there is no hit. At \(\ell>0\) the first
hit closes with \(s_{m-\ell+1}=b_{(\ell-1)\bmod 2}\). Consequently membership in \(K\)
alternates exactly \(m\) times.

\subsection{Why the alternating labels cannot share a vertex}\label{sec:C.3}

The following single test fixes the sequence of slots through the first \(d\).
\[
 F_m=\Gamma_j^* s_1\Gamma_j^* s_2\cdots
                    \Gamma_j^* s_m\{\varepsilon\}d A^* .
\]
We have \(F_m\in P_2\subseteq P_j\), since all gaps are in \(B_1\). For each slot \(r\) let
\(J_{m,r}\) be the same product with its \(r\)-th block gap restricted to \(\Gamma_j^*\cap
H_j\). This belongs to \(P_j\) by the lattice and flattening properties. On \(F_m\) the
truth vector of these \(m\) tests determines \(K\) by the first hit rule. This is an
equality of regular languages on finite words and therefore holds on their clopen
extensions.

In particular \(F_m\) is upward closed for \(\le_j\), contains \(p_m\), and every
\(\sim_j\)-class in \(F_m\) has just one value of acceptance. In this entire upper region,
along any increasing chain, each of the \(m\) bits can change only once, so acceptance
changes at most \(m\) times. Chain \eqref{eq:C3} attains the bound. The fixed DFA is
independent of \(m\). Only the tests restricting the region depend on \(m\).

\subsection{The precise side-test instance}\label{sec:C.4}

At \(i=n\) let \(E(x)\) be the downset generated by the one-vertex marking \(\{\mu(x)\}\).
The color
\[
                         a(x)=(\mu(x),E(x),0)
\]
is true at every word \(x\). At atoms this follows by reflexivity. Products of these
one-vertex downsets give exactly the one-vertex downset of the product label, and closed
generation gives the assertion at all words. In particular \(a(p_m)\) is idempotent on its
slice. The next grade is available since \(G_i\ge1\).

The old row of Section~\ref{sec:9.1} has color \(a(p_m)\) and the
full lower coordinates at their caps. Its side test admits the
one-vertex middle branch \(D\) labeled \(\mu(p_m)\), since
\(D\in\mathcal L_i(\Pi_i(p_m))\). The request \(R\) consists of
the old root with a single branch of index \(j\), a chain of \(m\)
vertices carrying the labels
\[
                    \mu(x_{m,1}),\ldots,\mu(x_{m,m})
\]
and grade \(h_i=0\) at each vertex. There are no other children.
By \eqref{eq:C3}, the template marked by the respective single colors
\(a(x_{m,\ell})\) is satisfied above \(p_m\). Its size is \(m\), so
the old row supports \(R\).

Retaining the old root prefixes \(\mu(p_m)\) to this chain, giving
a \(j\)-branch of \(m+1\) vertices with alternating acceptance values.
A true row supporting the join at \(v\in F_m\) would have its
\(j\)-coordinate contained in \(\Pi_j(v)\), so every class of a
witnessing template would lie in \(F_m\). Since truth of a color fixes
its label, Section~\ref{sec:C.3} forces a strict step at every edge
of the chain. Thus width \(m\) fails for \emph{every} \(v\in F_m\),
in particular for all \(v\ge_j p_m\), whatever grades the new root
receives.

Conversely, at width \(m+1\) the full chain \eqref{eq:C3} with singleton
markings \(a(x_{m,\ell})\), including \(\ell=0\), is a template
satisfied above \(p_m\). By \eqref{eq:10}, adjoining \(\Pi_i(p_m)\)
to \(\mu(p_m)\) at grade \(G_i\) and then the lower profiles at their
caps gives a true row at the new root. It supports the join with the
retained old root still at grade zero at \(i\). This proves sharpness.

Lemma~\ref{res:9.1} allows the supporting row to lie outside \(F_m\).
The centers in Appendix~\ref{sec:B} preserve the finite upper colors
and the required lower permissions, but need not preserve \(F_m\).

\subsection{The level of the example}\label{sec:C.5}

Any \(B_j\)-language is a Boolean combination of a fixed finite list of \(P_j\)-tests. Its
value changes along a \(\le_j\)-chain at most as many times as the length of that list. By
\eqref{eq:C3}, \(K\notin B_j\).

For the upper bound write \(H=\Gamma_j^*\cap H_j\), \(Y=(\Gamma_j\cup\{b_0,b_1\})^*\) and
let \(Y_0\) be the language in \(Y\) with no completed hit. Its complement within \(Y\) is
the union of \(H b Y\) and \(Y b' H b Y\) over closing letters \(b,b'\). These products
belong to \(P_j\), so \(Y_0\in B_j\). The desired language is
\[
                  H b_0 A^*\ \cup\
              \bigcup_{b\in\{b_0,b_1\}} (Y_0/b)\,b\,H b_0 A^* .
\]
The quotient excludes a hit at the preceding closing letter as well. All gaps belong to
\(B_j\), giving \(K\in P_{j+1}\). This proves Theorem~\ref{res:C.1}. \qed

\section{Aperiodic examples that use every predecessor level}\label{sec:D}

For every \(n\ge1\) we give a DFA with \(n+3\) states over \(n+3\)
letters whose language lies in \(P_{n+1}\) and outside \(B_n\) for
\emph{both} bases. A language expression gives the upper bound.
For the lower bound we exhibit a list for Section~\ref{sec:2}
independently of the compactness argument for completeness. The last insertion refers to a product of
its own conclusion. Earlier insertions justify the nested comparisons
in this reference.

The verifier supplies the constructed list to the pointlikeness routine
and rechecks the evidence. At level five the embedded automaton and
serialized list also allow a direct check independent of the constructor.

\subsection{The languages}\label{sec:D.1}

The letters \(a,c,d_1,\ldots,d_{n-1},A,B\) are distinct. Here \(D_j\)
denotes a delimiter set, with \(D_j=\{d_j\}\) for \(1\le j<n\)
and \(D_n=\{A,B\}\). Let \(\Gamma_0=\{a,c\}\) and
\(\Gamma_j=\Gamma_{j-1}\cup D_j\). The language \(H_0\subseteq\Gamma_0^*\)
tests for \(a\). In a word over \(\Gamma_j\) with \(j>0\), each
delimiter in \(D_j\) completes a block extending back to the previous
such delimiter or the beginning of the word. Its content excludes the
delimiters and may be empty. A final unterminated segment does not count.

\begin{itemize}
\item A completed block is a hit if its content is in \(H_{j-1}\).
\item The language \(H_j\) says that there are no hits.
\item The example \(K_n\) says that the \emph{first hit} at index \(n\) exists and has
closing letter \(A\).
\end{itemize}

At index zero, states 0 and 1 record absence and presence of \(a\),
and \(c\) acts as the identity. At \(1\le j<n\), the additional state
\(j+1\) records that a hit has occurred at index \(j\) and absorbs
\(\Gamma_j\). From a lower state, \(d_j\) leads to \(j+1\) if
\(H_{j-1}\) holds and resets to 0 otherwise. For \(j-1>0\) the lower
machine satisfies \(H_{j-1}\) exactly outside state \(j\). At the top, a nonhit resets the machine to 0, while a hit closed by
\(A\) or \(B\) leads to the absorbing state \(n+1\) or \(n+2\),
respectively. State 0 is initial and only \(n+1\) accepts. Induction
on the block definition proves the transition rule.

Aperiodicity follows by induction. At the bottom every action is
constant or the identity. A word without a new delimiter acts by the
lower transformation and fixes the new absorbing states. Otherwise
each lower state reaches an absorbing outcome or the common state
determined by the suffix after the last delimiter. One more application
fixes this state or reaches an absorbing outcome. Powers thus stabilize,
also with the alphabet mask.

\subsection{Upper bound by marked products}\label{sec:D.2}

Over the full alphabet, each segment is restricted to its indicated
subalphabet, a condition in \(B_1\) by one-letter tests. The induction
starts with \(H_0,H_1\in B_1\), since a hit for \(H_1\) is exactly an
occurrence of \(a\) before some delimiter of \(D_1\).
For \(j\ge2\), a hit has one of the forms
\[
    H_{j-1}\,d\,\Gamma_j^*,
    \qquad
    \Gamma_j^*\,d'\,H_{j-1}\,d\,\Gamma_j^*
      \quad(d',d\in D_j).
\]
The gap \(H_{j-1}\) excludes delimiters of index \(j\). By induction
it belongs to \(B_{j-1}\), so the union is in \(P_j\) and its
complement within \(\Gamma_j^*\) gives \(H_j\in B_j\).

Distinguishing the first hit gives \(K_n\) as the union of
\[
     H_{n-1}\,A\,\Gamma_n^*,
     \qquad
     (H_n/d)\,d\,H_{n-1}\,A\,\Gamma_n^*
       \quad(d\in D_n),
\]
where \(H_n/d=\{x:xd\in H_n\}\). The quotient condition excludes any earlier hit, including
at the displayed \(d\). Every gap lies in \(B_n\), using quotient closure from
Section~\ref{sec:1}. This gives \(K_n\in P_{n+1}\).

\subsection{The lower-bound list}\label{sec:D.3}

Let \(\mu\) be the transition action with alphabet masks. Words also
denote their labels. In this finite aperiodic image \(z^\infty\) means
any stabilized positive power, for instance \(z^r\) for the least
positive \(r\) with \(z^r=z^{r+1}\). All representatives are finite.

A constant forest of label \(b\) at index \(j\) means permission for every \(j\)-branch with
all labels \(b\) and all its grades zero. A pure row for a word has all-zero root grades and
constant forests at every index at its own label. Such rows follow from atoms and products.
For ST the \(1\)-branch test of a pure atom is witnessed by the same row.

For \(j\ge1\), \(x\Rightarrow_j y\) denotes a row at \(x\) with
\(h_j=1\) and all other root grades zero. Its \(j\)-forest is constant
at \(y\), its higher forests constant at \(x\), and it has no lower
branches. This notation leaves open how individual representatives
compare. Weakening a pure row gives \(x\Rightarrow_j x\), and rows
at the same index multiply coordinatewise.

The induction rests on one consequence of insertion. Suppose \(z^2=z\)
and \(x\Rightarrow_{j-1}z\) is available, with base agreement in place
of a row at \(j=1\). Then we obtain
\[
                        z\Rightarrow_j z x z .
\]
The premise is the pure \(z\) row weakened to indices at least \(j\),
and \(Z\) consists of the constant \(j\)-branches at \(x\). Each
retained permission splits into two identical copies by \(z^2=z\).
At index \(j\) the flanks and middle multiply to \(zxz\) at every
vertex. For \(j>1\) the predecessor row permits the middle tree at
\(x\) together with the old word as a child of index \(j-1\) carrying
all its retained constant forests. At \(j=1\) the pure \(x\) row and
base agreement suffice.

The initial words are \(U_0=a,\ V_0=c\). For \(1\le j<n\) let
\[
   z=(V_{j-1}d_j)^\infty,\qquad x=z U_{j-1}d_j,\qquad
   U_j=z,\qquad V_j=z x z .
\]
We claim inductively that \(U_j\in H_j\), \(V_j\notin H_j\) and
\(U_j\Rightarrow_j V_j\) for \(1\le j<n\). The membership assertions
start with \(a\in H_0\) and \(c\notin H_0\). By induction all completed
blocks of \(z\) are nonhits and the extra block of \(x\) is a hit.
For \(j=1\) the words \(x,z\) are both nonempty, so base agreement
holds. For \(j>1\), multiplying the preceding pair on the left and
right by diagonal rows gives \(x\Rightarrow_{j-1}z\), since
\(z V_{j-1}d_j=z\) as image labels. The insertion above gives the
required row in either case.

\subsection{The cyclic top step}\label{sec:D.4}

Write \(U=U_{n-1},\, V=V_{n-1}\), and use the labels
\[
   e=(V A V B)^\infty,\qquad s_A=e U A e,\qquad
   s_B=e U B e,\qquad S=\{s_A,s_B\}.
\]
The action of \(e\) sends each state to a final outcome or to 0, and sends 0 to 0. From 0
the words \(V A,V B\) both reset to 0 and \(U A,U B\) reach opposite outcomes. It follows
directly that
\[
  e^2=e,\qquad e V A e=e V B e=e,\qquad
  es=se=s,\qquad st=s\quad(s,t\in S).
\]
The mask of \(e\) includes all letters of \(V,A,B\), and the masks of \(s_A,s_B\) agree and
contain that of \(e\). Thus the identities hold also with alphabet masks. The labels in
\(S\) disagree on acceptance from 0. For \(n>1\) we have \(s\Rightarrow_{n-1}e\) for each
\(s\in S\) by multiplying the preceding pair with diagonals. At \(n=1\) we use the two pure
rows and base agreement.

The last insertion must allow both labels in one middle tree. Its
premise is the pure row at \(e\) restricted to index \(n\) and, if
\(n>1\), index \(n-1\). The middle language \(Z\) consists of
\emph{all} \(n\)-branches over \(S\). Since \(eSe=S\), insertion at
\(n\) permits \(Z\) itself and preserves the constant \((n-1)\)-forest
when present. The new root grades are \(h_n=1\) and zero elsewhere.

The rows supporting this insertion come from its own conclusion.
For each \(s\in S\) the predecessor row (the pure row when \(n=1\))
admits promotion to the new root grades. Its product on the right of
the conclusion is a row at \(s\) with the same permissions, by
\(S s=S\) and \(e^2=e\). Thus the root label of a middle tree selects
one of two product rows, each able to serve the entire tree.

At \(n=1\) both labels agree with \(e\) at the base, and the selected
row supports the middle tree with its new root grade. At \(n>1\)
the old word and its retained constant forests fit one \((n-1)\)-branch
at \(e\), with \(h_n=0\) on the old word. There are no lower branches.
This verifies the cyclic tests. Since the query accepts every path
over \(S\), Proposition~\ref{res:3.1} gives pointlikeness at \(n\).
The two labels disagree on acceptance, so \(K_n\notin B_n\).

\subsection{An eight-state example at level five}\label{sec:D.5}

For \(n=5\) the transition table below has initial state 0 and sole
accepting state 6. The preceding argument puts this language in
positive level six and outside Boolean level five.

\begin{center}
\begin{tabular}{c*{8}{c}}
\toprule
State & \(a\) & \(c\) & \(d_1\) & \(d_2\) & \(d_3\) & \(d_4\) & \(A\) & \(B\) \\
\midrule
0 & 1 & 0 & 0 & 3 & 4 & 5 & 6 & 7 \\
1 & 1 & 1 & 2 & 3 & 4 & 5 & 6 & 7 \\
2 & 2 & 2 & 2 & 0 & 4 & 5 & 6 & 7 \\
3 & 3 & 3 & 3 & 3 & 0 & 5 & 6 & 7 \\
4 & 4 & 4 & 4 & 4 & 4 & 0 & 6 & 7 \\
5 & 5 & 5 & 5 & 5 & 5 & 5 & 0 & 0 \\
6 & 6 & 6 & 6 & 6 & 6 & 6 & 6 & 6 \\
7 & 7 & 7 & 7 & 7 & 7 & 7 & 7 & 7 \\
\bottomrule
\end{tabular}
\end{center}

Under the first-discovery numbering, \(s_A\) has label 2778 and \(s_B\) has label 2776. They
send states 0 through 5 to 6 and 7 respectively, fix the other two states, and have the full
alphabet mask. There are 2,928 image elements, 132 grammar states and 72 proof rows.

With numbering from zero, the insertions at indices 1 through 5 are rows 9, 21, 33, 45 and
67. Each uses the immediately preceding row as ordinary premise. The query is row 67. The old idempotent has label 2897.
The two middle starts, states 130 and 131 of the grammar, allow every
tree of index 5 over \(S\). The last four rows explain how a later
row can supply a witness without being an ordinary premise.

\begin{center}
\begin{tabular}{@{}rcll@{}}
\toprule
Row & Label & Ordinary derivation & Permission at index 5\\
\midrule
67 & 2897 & Insertion from row 66 & All trees over \(S\)\\
68 & 2778 & Promotion of row 58 & Constant at \(s_A\)\\
69 & 2778 & Product of rows 67 and 68 & All trees over \(S\)\\
70 & 2776 & Promotion of row 65 & Constant at \(s_B\)\\
71 & 2776 & Product of rows 67 and 70 & All trees over \(S\)\\
\bottomrule
\end{tabular}
\end{center}

The middle root determines whether row 69 or row 71 serves the joint
test. A promotion alone could not supply a middle tree containing both
labels. The products retain the whole tree language by \(Ss=S\) for
each \(s\in S\). Truncation after row 67 therefore fails its joint test.
The intact list has cost \(132+72+1=205\) in the enumeration of
Section~\ref{sec:10.3}.

Running the same construction for \(n=8\) gives 33,078 image elements, 306 grammar states and 108 proof rows.
These are sizes of particular certificates. No minimality is claimed.

\clearpage
\section*{Formalization}
\pdfbookmark[1]{Formalization}{formal}
The \href{https://doi.org/10.5281/zenodo.25767332}{archived Lean~4 companion}
proves the main theorem for complete deterministic
finite automata. The theorems \texttt{cover\_correct},
\texttt{separate\_correct} and \texttt{member\_correct} establish correctness
of the three decision procedures for both bases and every integer level,
including level zero. The searches are proved to terminate, with no
running-time bound. The companion also proves all fourteen numbered
results from Proposition~\ref{res:3.1} through Theorem~\ref{res:C.1}.
In the latter, the obstruction holds for every choice of the new grades.
The proof of Proposition~\ref{res:A.4} in the companion uses a common
size cutoff and a different computable counting bound.

The evaluations in \texttt{Examples.lean} use one-state automata over
the empty alphabet. They are separate from the proofs. The formal
scope excludes the Python implementation and unnumbered arguments,
including the padding reduction, the refinements of the stage and
width bounds, the finite-basis extension and the finite model theorem
in Sections~\ref{sec:finitebases} and~\ref{sec:alltrees}, the particular
estimate \eqref{eq:A6} and the examples in Appendix~\ref{sec:D}.

\section*{Author contributions and use of AI}
\pdfbookmark[1]{Author contributions and use of AI}{contributions}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.

\end{document}